\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Random projections of the cube in growing dimension: an exact second moment and a central limit theorem},pdfauthor={Adam Guetz}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\renewcommand{\P}{\mathbb P}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\tr}{tr}
\newcommand{\dW}{d_{\mathrm W}}

\title[Random projections of the cube in growing dimension]{Random projections of the cube in growing dimension: an exact second moment and a central limit theorem}
\author{Adam Guetz}
\address{Learned Response Labs}
\email{learnedresponselabs@gmail.com}
\thanks{ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}. See
\hyperref[process]{A note on process} for authorship and review status.}
\date{December 15, 2026}

\begin{document}

\begin{abstract}
Let $V$ be a uniformly random $k$-dimensional subspace of $\R^n$, and let $X$ be the $k$-volume of the orthogonal
projection of the cube $[0,1]^n$ onto $V$, divided by its universal upper bound $\binom nk^{1/2}$. After centering and
scaling, $X$ is asymptotically normal for every sequence $k=k(n)$; the central limit theorems cited here hold $k$ fixed.
The relative variance is sharp: $\frac18-n/(2k(n-k))<n\Var X/(\E X)^2<n/(8n+3)$ for all $1\le k<n$. When $k$ and $n-k$
both grow, the Wasserstein distance to a standard normal law is $O(\min(k,n-k)^{-1/2})$: $X$ has an exactly computable
covariance with the sum of the squared diagonal entries of the projection matrix, a low-degree eigenfunction of the
Laplacian on the Grassmannian up to a constant, and is asymptotically linear in it. The variance bound rests on an exact
second moment, $\E X^2=\sqrt{2/\pi}\,\E[1/\E\chi_{T+1}]$, where $T=|B'\setminus B|$ for independent uniformly random
$k$-subsets $B,B'$ of $\{1,\dots,n\}$ and $\chi_m$ is a chi variable with $m$ degrees of freedom; it is a hypergeometric
series with positive terms.
As an application, an exact sampler for $k$-subsets $B$ of the columns of a Gaussian $k\times n$ matrix $A$, drawn with
probability proportional to $|\det A_B|$, accepts with probability exactly $X$ when the column weights are uniform, and
when $k$ and $n-k$ both grow its mean cost over $A$ is asymptotically $(\pi k(n-k)/(2n))^{1/4}$ proposals per sample. In
the same regime the best weights raise the acceptance rate by a factor that tends to $e^{1/4}$ in probability and lower the
average cost by the same factor. Explicit weights computed from the diagonal of the projection matrix do as well
asymptotically, and for every matrix of full row rank they accept at least as often as uniform weights.
\end{abstract}

\maketitle

\section{Introduction}

Let $1\le k<n$, let $N=\binom nk$, and let $V$ be a random $k$-dimensional subspace of $\R^n$ with the
rotation-invariant law. Choose a $k\times n$ matrix $Q$ whose rows are an orthonormal basis of $V$, and for a $k$-subset
$B\subseteq[n]=\{1,\dots,n\}$ let $Q_B$ be the $k\times k$ submatrix of columns in $B$. The numbers $\det Q_B$ are the
Pl\"ucker coordinates of $V$, defined up to a common sign, and $\sum_B(\det Q_B)^2=1$ by the Cauchy--Binet formula. The
orthogonal projection of the cube $C_n=[0,1]^n$ onto $V$ is the zonotope generated by the projected unit vectors, whose
coordinates in the basis $Q$ are the columns of $Q$, so its volume is \cite{Shephard1974,McMullen1984}
\[
  \vol_k(P_VC_n)=\sum_{|B|=k}|\det Q_B| .
\]
By Cauchy--Schwarz this is at most $\sqrt N$ (the bound of Chakerian and Filliman \cite{ChakerianFilliman1986}), and we
study
\[
  X=X_{k,n}=\frac{\vol_k(P_VC_n)}{\sqrt N}\in(0,1].
\]
By a theorem of McMullen and of Chakerian and Filliman \cite{McMullen1984,ChakerianFilliman1986} the projections onto $V$ and onto $V^\perp$ have the same volume, so
$X_{k,n}$ and $X_{n-k,n}$ have the same law.

\subsection*{What is known}
The mean of $X$ follows from Kubota's formula \cite{Schneider2014}. When $k$ is fixed and $n\to\infty$, Paouris,
Pivovarov and Zinn proved a central limit theorem for $\vol_k(P_VC_n)$ \cite{PaourisPivovarovZinn2014}, and Prochno,
Th\"ale and Tuchel give explicit centering and variance parameters for the limiting normal law \cite[Remark~2.1]{ProchnoThaeleTuchel2024}; Kabluchko, Prochno
and Th\"ale study random projections of the cube and of product measures at fixed dimension
\cite{KabluchkoProchnoThaele2021}. Vitale expressed the expected absolute determinant of a square matrix with independent, identically
distributed columns as a multiple of the volume of a zonoid \cite{Vitale1991}, and Schneider extended this to the
expected valuations of random zonotopes, with a central limit theorem as the number of segments grows in fixed
dimension \cite{SchneiderZonotopes2024}. For $k$ growing with $n$, Paouris, Pivovarov and Valettas prove concentration of the
volume radius $(\vol_k(P_EA)/\omega_k)^{1/k}$ of random projections of any symmetric convex body $A$, for $k$ up to a
parameter of $A$ that is of order $n$ for the cube \cite[Theorem~1.2]{PaourisPivovarovValettas2019}. Because the volume
is raised to the power $1/k$, a relative deviation $\varepsilon$ of the radius allows the volume to move by a factor
of about $e^{\pm k\varepsilon}$, and the deviations covered there are at least of order $\sqrt{k/n}$ up to a
logarithm, so for $k$ proportional to $n$ that result leaves the volume itself undetermined up to exponential factors.
The same authors study Gaussian images of convex bodies, which include Gaussian zonotopes, non-asymptotically
\cite{PaourisPivovarovValettasGaussian2019}, and Kabluchko, Marynych and Prochno give exact and asymptotic intrinsic volumes of
$\ell_p$-balls for $1<p<\infty$ with an index proportional to $n$, hence the expected volumes of their random projections
\cite[Remark~2.16]{KabluchkoMarynychProchno2026}. We found no exact second moment of $\vol_k(P_VC_n)$ at finite $k$ and
$n$, and no concentration or central limit theorem for the volume itself when $k$ is proportional to $n$; our search of the literature was not
exhaustive.

\subsection*{Results}
Write $\psi(m)=\E\chi_m=\sqrt2\,\Gamma(\tfrac{m+1}2)/\Gamma(\tfrac m2)$ for the mean of a chi variable with $m$ degrees
of freedom, and
\[
  \kappa=\frac{k(n-k)}n,\qquad c=\frac2\pi .
\]
Note that $\kappa\ge\min(k,n-k)/2$, so $\kappa\to\infty$ exactly when $k$ and $n-k$ both do.

\begin{theorem}\label{thm:main}
Let $1\le k<n$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item $\displaystyle \E X=\Big(\frac2\pi\Big)^{1/4}\Big(\frac{\psi(n+1)}{\psi(k+1)\,\psi(n-k+1)}\Big)^{1/2}.$
\item $\displaystyle \E X^2=\sqrt{\frac2\pi}\;\E\Big[\frac1{\psi(T+1)}\Big]$, where $T=|B'\setminus B|$ for independent
uniform $k$-subsets $B,B'$ of $[n]$, so that $\P(T=t)=\binom kt\binom{n-k}t/\binom nk$.
\item $\displaystyle \frac18-\frac1{2\kappa}\,<\,n\,\frac{\Var X}{(\E X)^2}\,<\,\frac n{8n+3}\,<\,\frac18.$
\item The mean satisfies
\[
  \Big(\frac2\pi\Big)^{1/4}\Big(\frac{n+\frac12}{(k+c)(n-k+c)}\Big)^{1/4}\le\E X\le
  \Big(\frac2\pi\Big)^{1/4}\Big(\frac{n+c}{(k+\frac12)(n-k+\frac12)}\Big)^{1/4};
\]
in particular
$0.698\,\kappa^{-1/4}<\E X\le0.894\,(1+c/n)^{1/4}\kappa^{-1/4}$.
\item When $k$ and $n-k$ both tend to infinity,
\[
  n\,\frac{\Var X}{(\E X)^2}=\frac18-\frac1{16\,\kappa}-\frac{15}{128\,n}+O\Big(\frac1{\kappa\,\min(k,n-k)}\Big).
\]
\end{enumerate}
\end{theorem}

Part (a) is Kubota's formula in another form (Remark~\ref{rem:kubota}). We derive (b) by conditioning on shared columns,
and (c) and (e) from an exact series for $\E X^2$ (Proposition~\ref{prop:series}); (d) is a classical inequality for
ratios of gamma functions.

\begin{corollary}\label{cor:conc}
For $\theta>0$, $\P(|X-\E X|\ge\theta\,\E X)<1/((8n+3)\,\theta^2)$. In particular, outside an event of probability
less than $1/(2n)$,
\[
  0.349\,\kappa^{-1/4}\le X\le 1.34\,(1+c/n)^{1/4}\kappa^{-1/4}.
\]
As $n\to\infty$, $X/\E X\to1$ in probability, whatever $k=k(n)$ is; if $k$ and $n-k$ both tend to infinity, then also
$X\,\kappa^{1/4}\to(2/\pi)^{1/4}$ in probability.
\end{corollary}

The fluctuations of $X$ are those of a simpler quantity. Let $P$ be the matrix of the orthogonal projection onto $V$, let
$h_i=P_{ii}$, the squared length of the projection of the $i$-th unit vector, and put $S=\sum_ih_i^2$. Since
$\sum_ih_i=k$, $S$ measures how unevenly $V$ lies with respect to the coordinate axes. Write $\dW$ for the Wasserstein
distance between laws, the supremum of $|\E f(Y)-\E f(Y')|$ over functions $f$ with Lipschitz constant $1$.

\begin{theorem}\label{thm:clt}
Let $Z$ be a standard normal variable.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item For all $1\le k<n$ the correlation $\rho$ of $X$ and $S$ is negative, and
$\displaystyle\rho^2>\frac{k\,(n-k)}{(k+2)(n-k+2)}$.
\item There is an absolute constant $C$ such that, for all $1\le k<n$,
\[
  \dW\Big(\frac{X-\E X}{\sqrt{\Var X}},\,Z\Big)\le\frac C{\sqrt{\min(k,n-k)}}
  \quad\text{and}\quad
  \dW\Big(\frac{S-\E S}{\sqrt{\Var S}},\,Z\Big)\le\frac C{\sqrt n} .
\]
\item As $n\to\infty$, $(X-\E X)/\sqrt{\Var X}$ converges in law to $Z$, whatever $k=k(n)$ is. If $k$ and $n-k$ both tend
to infinity, then also $\sqrt{8n}\,(X/\E X-1)\to Z$ in law.
\end{enumerate}
\end{theorem}

For bounded $\min(k,n-k)$, part (c) is the theorem of Paouris, Pivovarov and Zinn (a direct computation when it is $1$), and the first bound in (b) says nothing. Parts (a) and (b) are
proved in Section~\ref{sec:clt} from the variance bound of Theorem~\ref{thm:main}(c), the exact covariance of $X$ and $S$, and Stein's
method for eigenfunctions of a Laplacian \cite{Meckes2009}.

Section~\ref{sec:prelim} collects two lemmas, Section~\ref{sec:moments} proves parts (a) and (b) of
Theorem~\ref{thm:main}, and Section~\ref{sec:var} proves the rest of it. Section~\ref{sec:sampler} gives the application that
motivated this note: the acceptance rate of an exact sampler for $k$-subsets $B$ of columns with probability
proportional to $|\det A_B|$ \cite{GuetzZonotope2026} is exactly $X$ for the row space of $A$ when the sampler's
weights are uniform. Section~\ref{sec:weights} determines what the best weights gain: for a uniformly random row space the best acceptance rate divided by $X$
tends to $e^{1/4}$ in probability when $k$ and $n-k$ both tend to infinity, and explicit weights, computed from the numbers $h_i$, have the same limit (Theorem~\ref{thm:weights}); for every row space they accept at least as often as uniform weights (Proposition~\ref{prop:explicit}). Section~\ref{sec:lengths} treats columns of unequal length. For independent uniform directions and positive lengths independent of the directions,
weighting each column by its length gives a lower bound on the root mean square acceptance rate asymptotic to $(2e/(\pi k))^{1/4}$ (Proposition~\ref{prop:lengths}).
Section~\ref{sec:cost} averages the cost over matrices: $\E X\cdot\E(1/X)=1+\Var X/(\E X)^2+O(n^{-5/4})$ uniformly in $k$, so when $k$ and $n-k$ both grow, for Gaussian matrices the mean number of proposals
per exact sample is asymptotic to $(\pi\kappa/2)^{1/4}$, and to $(\pi\kappa/(2e))^{1/4}$ with the best weights (Theorem~\ref{thm:cost}) and with the explicit weights (Corollary~\ref{cor:explicitcost}). It also treats fixed $k$: when no column carries a fixed fraction of the total length, length weights are optimal up to a factor
that tends to $1$ (Theorem~\ref{thm:fixedk}), and for Gaussian matrices the best weights gain the factor $(k/\psi(k)^2)^{k/2}$, which tends to $e^{1/4}$ (Corollary~\ref{cor:fixedk}).

\section{Two lemmas}\label{sec:prelim}

\begin{lemma}\label{lem:chi}
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item $\psi(m)\,\psi(m+1)=m$ for $m\ge1$.
\item $j+\frac12<\psi(j+1)^2\le j+\frac2\pi$ for every integer $j\ge0$.
\item For integers $0\le a<b$, $\displaystyle\prod_{m=a+1}^{b}\frac{\psi(m)^2}m=\frac{\psi(a+1)}{\psi(b+1)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\psi(m)\psi(m+1)=2\,\Gamma(\frac m2+1)/\Gamma(\frac m2)=m$. (b) $\psi(j+1)^2=2r(j/2)^2$ with
$r(x)=\Gamma(x+1)/\Gamma(x+\frac12)$, and Watson's inequality $x+\frac14<r(x)^2\le x+\frac1\pi$ for $x\ge0$
\cite{Watson1959} (the lower bound is also in \cite{Kershaw1983}). (c) By (a), $\psi(m)^2/m=\psi(m)/\psi(m+1)$, and
the product telescopes.
\end{proof}

For a $j\times j$ matrix $G_j$ with independent standard Gaussian entries let $m_j=\E|\det G_j|$, with $m_0=1$.

\begin{lemma}\label{lem:gauss}
Let $G$ be a $k\times n$ matrix with independent standard Gaussian entries, and write $G=LQ$ with $L$ lower triangular
with positive diagonal and $Q$ with orthonormal rows. Then $L$ and $Q$ are independent, the row space of $Q$ is a
uniformly random $k$-dimensional subspace $V$, the diagonal entries $L_{ii}$ are independent with $L_{ii}\sim\chi_{n-i+1}$,
and
\[
  X=\frac{\sum_B|\det G_B|}{\sqrt{N\det(GG^{\mathsf T})}} .
\]
Moreover $m_j=\prod_{i=1}^j\psi(i)$, and $m_j^2/j!=\sqrt{2/\pi}\,/\psi(j+1)$.
\end{lemma}

\begin{proof}
The factorisation is Gram--Schmidt on the rows, unique when $G$ has full rank, which holds almost surely; $L_{ii}$ is the
distance from the $i$-th row to the span of the earlier ones, which gives Bartlett's decomposition of the law of $L$
\cite{Muirhead1982}. For a fixed orthogonal $n\times n$ matrix $O$, $GO$ has the law of $G$ and $GO=L(QO)$
is again such a factorisation, so by uniqueness $(L,QO)$ has the law of $(L,Q)$. The same then holds for a
Haar-distributed orthogonal $O$ independent of $G$. Given $(L,Q)$, the matrix $QO$ has the invariant law on the
Stiefel manifold, because the orthogonal group acts transitively there; so $QO$ is independent of $L$ with that law.
Hence $Q$ has the invariant law independently of $L$, and its row space is uniform. Since $\det G_B=\det L\det Q_B$ and
$\det(GG^{\mathsf T})=(\det L)^2$, the displayed identity follows. The case $k=n$ gives $|\det G_j|=\prod_iL_{ii}$ with
$L_{ii}\sim\chi_{j-i+1}$, so $m_j=\prod_{i=1}^j\psi(i)$, and then $m_j^2/j!=\prod_{i=1}^j\psi(i)^2/i=\psi(1)/\psi(j+1)$
by Lemma~\ref{lem:chi}(c), with $\psi(1)=\sqrt{2/\pi}$.
\end{proof}

\section{The exact moments}\label{sec:moments}

Throughout, $G=LQ$ is as in Lemma~\ref{lem:gauss}, so $X=N^{-1/2}\sum_B|\det Q_B|$ with $Q$ independent of $L$, and
\[
  \E|\det L|=\prod_{m=n-k+1}^n\psi(m),\qquad \E(\det L)^2=\prod_{m=n-k+1}^n m=N\,k! .
\]

\begin{proof}[Proof of Theorem~\ref{thm:main}(a)]
For each $B$, $G_B$ is a $k\times k$ Gaussian matrix, so $m_k=\E|\det G_B|=\E|\det L|\,\E|\det Q_B|$. Hence
\[
  \E X=\sqrt N\,\frac{m_k}{\prod_{m=n-k+1}^n\psi(m)}
  =\frac{m_k}{\sqrt{k!}}\prod_{m=n-k+1}^n\frac{\sqrt m}{\psi(m)} .
\]
By Lemma~\ref{lem:gauss} the first factor is $(\sqrt{2/\pi}/\psi(k+1))^{1/2}$, and by Lemma~\ref{lem:chi}(c) with
$a=n-k$, $b=n$ the product is $(\psi(n+1)/\psi(n-k+1))^{1/2}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(b)]
We have $\E X^2=N^{-1}\sum_{B,B'}\E|\det Q_B\det Q_{B'}|$, and
$\E|\det G_B\det G_{B'}|=\E(\det L)^2\,\E|\det Q_B\det Q_{B'}|$ by independence. Fix $B,B'$ with $|B\cap B'|=s$ and
put $t=k-s$. Up to the order of columns, $G_B=[S,U]$ and $G_{B'}=[S,U']$, where $S$ is $k\times s$ and $U,U'$ are
$k\times t$, all three independent and Gaussian. Given $S$, which has full column rank almost surely, let $E_S$ be a
$k\times t$ matrix whose columns are an orthonormal basis of the orthogonal complement of the column space of $S$.
Subtracting from $U$ its projection onto the column space of $S$ does not change $\det[S,U]$, so
$|\det[S,U]|=\vol_s(S)\,|\det(E_S^{\mathsf T}U)|$, and likewise for $U'$. Given $S$, the matrices
$E_S^{\mathsf T}U$ and $E_S^{\mathsf T}U'$ are independent $t\times t$ matrices with independent standard Gaussian
entries. Therefore
\begin{gather*}
  \E\big[|\det G_B\det G_{B'}|\;\big|\;S\big]=\vol_s(S)^2\,m_t^2,\\
  \E\vol_s(S)^2=\E\det(S^{\mathsf T}S)=k(k-1)\cdots(k-s+1)=\frac{k!}{t!},
\end{gather*}
the last by Gram--Schmidt on the columns of $S$. So $\E|\det Q_B\det Q_{B'}|=(k!/t!)\,m_t^2/(N\,k!)$, and averaging
over the $N^2$ ordered pairs,
\[
  \E X^2=N^{-1}\cdot N^2\cdot\E\Big[\frac{k!}{T!}\frac{m_T^2}{N\,k!}\Big]=\E\Big[\frac{m_T^2}{T!}\Big]
  =\sqrt{\frac2\pi}\;\E\Big[\frac1{\psi(T+1)}\Big]
\]
by Lemma~\ref{lem:gauss}. The law of $T$ counts the $k$-sets $B'$ with $k-t$ elements in $B$ and $t$ outside.
\end{proof}

\begin{remark}\label{rem:kubota}
Kubota's formula gives $\E\vol_k(P_VC_n)=\omega_k\,\omega_{n-k}/\omega_n$, where $\omega_j$ is the volume of the unit
ball in $\R^j$, because the $k$-th intrinsic volume of $C_n$ is $\binom nk$ \cite{Schneider2014}. So
$\E X=\omega_k\omega_{n-k}/(\omega_n\sqrt N)$, which is Theorem~\ref{thm:main}(a) in another form; the two expressions
agree numerically to $8\cdot10^{-13}$ on six pairs from $(2,5)$ to $(999,1000)$. The form with $\psi$ is the one that
pairs with part (b).
\end{remark}

\begin{remark}\label{rem:symmetry}
Both moments are symmetric under $k\leftrightarrow n-k$, as the duality requires: $T$ has the same law for
$k$-subsets and for their complements, since $|B'\setminus B|=|B^c\setminus B'^c|$.
\end{remark}

\section{An exact series and the variance}\label{sec:var}

Write $m=n-k$. For $t\ge0$ and $s\ge0$ put $f_s(t)=\Gamma(t+1)/\Gamma(t+1+s)$, and for $j\ge0$ let
\[
  \alpha_j=\frac{(\frac12)_j^2}{j!\,2^j},\quad\text{so}\quad \alpha_0=1,\ \ \alpha_1=\frac18,\ \
  \alpha_2=\frac9{128},\ \ \frac{\alpha_{j+1}}{\alpha_j}=\frac{(j+\frac12)^2}{2(j+1)},
\]
where $(x)_j=x(x+1)\cdots(x+j-1)$. Define
\[
  F(t)=\sum_{j\ge0}\frac{\alpha_j}{(t+\frac32)_j},\qquad
  H(k,m)=\sum_{j\ge0}\alpha_j\,\frac{(k+m+\frac32)_j}{(k+\frac32)_j\,(m+\frac32)_j}.
\]
In hypergeometric notation $F(t)={}_2F_1(\frac12,\frac12;t+\frac32;\frac12)$ and
$H(k,m)={}_3F_2(\frac12,\frac12,k+m+\frac32;k+\frac32,m+\frac32;\frac12)$. All terms are positive, and the ratios of
successive terms tend to $\frac12$, so both series converge.

\begin{proposition}\label{prop:series}
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item For every real $s\ge0$, $\displaystyle \E f_s(T)=\frac{f_s(k)\,f_s(m)}{f_s(n)}$.
\item $1/\psi(t+1)=f_{1/2}(t)\,F(t)$ for every integer $t\ge0$.
\item $\displaystyle \E X^2=\sqrt{\frac2\pi}\;\frac{f_{1/2}(k)f_{1/2}(m)}{f_{1/2}(n)}\,H(k,m)$ and
$\displaystyle \frac{\E X^2}{(\E X)^2}=\frac{F(n)\,H(k,m)}{F(k)\,F(m)}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Since $\binom mt\,t!=m!/(m-t)!$,
\begin{align*}
  \sum_t\binom kt\binom mt\frac{t!}{\Gamma(t+1+s)}
  &=\frac{m!}{\Gamma(m+1+s)}\sum_t\binom kt\binom{m+s}{m-t}\\
  &=\frac{m!}{\Gamma(m+1+s)}\binom{n+s}m
\end{align*}
by Vandermonde's identity, which is polynomial in $s$. The right side is $\Gamma(n+1+s)/(\Gamma(m+1+s)\Gamma(k+1+s))$,
and dividing by $\binom nk=n!/(k!\,m!)$ gives the claim. (b) By the beta integral,
\[
  \frac1{\psi(t+1)}=\frac{\Gamma(\frac{t+1}2)}{\sqrt2\,\Gamma(\frac t2+1)}
  =\sqrt{\frac2\pi}\int_0^1x^t(1-x^2)^{-1/2}\,dx .
\]
With $y=1-x$, $(1-x^2)^{-1/2}=(2y)^{-1/2}(1-\frac y2)^{-1/2}=(2y)^{-1/2}\sum_j\frac{(1/2)_j}{j!}(\frac y2)^j$, and
$\int_0^1x^ty^{j-1/2}dx=\Gamma(j+\frac12)f_{j+1/2}(t)$ with $\Gamma(j+\frac12)=\sqrt\pi\,(\frac12)_j$. Integrating term
by term, all terms being positive, gives $1/\psi(t+1)=\sum_j\alpha_jf_{j+1/2}(t)$, and
$f_{j+1/2}(t)=f_{1/2}(t)/(t+\frac32)_j$. (c) By Theorem~\ref{thm:main}(b), the series in (b) and part (a) with
$s=j+\frac12$, $\E X^2=\sqrt{2/\pi}\sum_j\alpha_jf_{j+1/2}(k)f_{j+1/2}(m)/f_{j+1/2}(n)$, which is the first formula. By
Theorem~\ref{thm:main}(a) and (b) of this proposition,
$(\E X)^2=\sqrt{2/\pi}\,f_{1/2}(k)F(k)f_{1/2}(m)F(m)/(f_{1/2}(n)F(n))$, and the second follows.
\end{proof}

Part (a) is the Chu--Vandermonde identity in gamma form. The function $f_{1/2}$ alone would give the ratio $1$, so the variance comes only from the factor $F$. The next lemma
compares the two series.

\begin{lemma}\label{lem:compare}
For $i\ge0$ let
\[
  s_i=\sum_{j\ge i}\binom ji\frac{\alpha_j}{(k+\frac32)_j},\qquad c_i=k(k-1)\cdots(k-i+1)\,s_i,
\]
so that $c_0=F(k)$. Then
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item $H(k,m)=\sum_{i=0}^kc_i/(m+\frac32)_i$;
\item $\displaystyle(i+1)(k-i)\,s_{i+1}=\sum_{r\ge0}\binom{i+r}i\frac{\alpha_{i+r}}{(k+\frac32)_{i+r}}
\Big(\frac{(i+\frac12)^2}2-\frac{r^2}2-ir\Big)$;
\item $c_i\le\alpha_iF(k)$ for all $i\ge0$, and $\displaystyle c_1=\alpha_1F(k)-\frac12\sum_{j\ge1}\frac{j^2\alpha_j}{(k+\frac32)_j}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Vandermonde's identity $(k+b)_j/(b)_j=\sum_i\binom ji\,k(k-1)\cdots(k-i+1)/(b)_i$; take $b=m+\frac32$ and exchange
the sums, whose terms are nonnegative. (b) Put $x=k+\frac32$. As $(x)_j=(x)_{j-1}(k+j+\frac12)$,
\begin{align*}
  \sum_{j\ge1}\binom j{i+1}\frac{(k+j+\frac12)\,\alpha_j}{(x)_j}
  &=\sum_{j\ge0}\binom{j+1}{i+1}\frac{\alpha_{j+1}}{(x)_j}\\
  &=\frac1{i+1}\sum_{j\ge0}\binom ji\frac{(j+\frac12)^2}2\,\frac{\alpha_j}{(x)_j},
\end{align*}
by the recursion for $\alpha_j$ and $\binom{j+1}{i+1}=\frac{j+1}{i+1}\binom ji$. Subtract
$\sum_j\binom j{i+1}(i+j+\frac12)\alpha_j/(x)_j$ from both sides and use $\binom j{i+1}=\frac{j-i}{i+1}\binom ji$. With
$j=i+r$ the bracket is $\frac12(i+r+\frac12)^2-r(2i+r+\frac12)=\frac12(i+\frac12)^2-\frac12r^2-ir$. (c) For $0\le i<k$,
(b) gives $(k-i)s_{i+1}\le\frac{(i+1/2)^2}{2(i+1)}s_i=\frac{\alpha_{i+1}}{\alpha_i}s_i$, so
$c_{i+1}\le(\alpha_{i+1}/\alpha_i)\,c_i$, and $c_i\le\alpha_ic_0$ by induction; $c_i=0$ for $i>k$. The formula for $c_1$ is
(b) at $i=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(c)]
Let $V=\Var X/(\E X)^2$. By Proposition~\ref{prop:series}(c),
\[
  1+V=\frac{F(n)\,H(k,m)}{F(k)\,F(m)} .
\]

\emph{Upper bound.} By Lemma~\ref{lem:compare}(a) and (c),
$H(k,m)<F(k)\sum_i\alpha_i/(m+\frac32)_i=F(k)F(m)$, strictly because $c_1<\alpha_1F(k)$. So $1+V<F(n)$. By the formula for
$c_1$ with $n$ in place of $k$, and $j\le j^2$,
\[
  n\,s_1\le\tfrac18F(n)-\tfrac12s_1,\qquad s_1=\sum_{j\ge1}\frac{j\,\alpha_j}{(n+\frac32)_j}\ge F(n)-1 ,
\]
so $(n+\frac12)(F(n)-1)\le\frac18F(n)$, that is, $F(n)-1\le1/(8n+3)$.

\emph{Lower bound.} By symmetry (Remark~\ref{rem:symmetry}) let $k\le m$, and put $a=k+\frac32$, $b=m+\frac32$, so
$\frac52\le a\le b$. By Lemma~\ref{lem:compare},
\[
  0<F(k)F(m)-H(k,m)\le\frac1{2b}\sum_{j\ge1}\frac{j^2\alpha_j}{(a)_j}+F(k)\sum_{i\ge2}\frac{\alpha_i}{(b)_i}.
\]
In the first sum the ratio of the terms $j+1$ and $j$ is $\frac{(j+1)(j+1/2)^2}{2j^2(a+j)}\le\frac9{14}$, as one checks at
$a=\frac52$, so the sum is at most $\frac{14}5\cdot\frac1{8a}=\frac7{20a}$. In the second the ratio is
$\frac{(i+1/2)^2}{2(i+1)(b+i)}<\frac12$, so the sum is at most $\frac9{64b(b+1)}<\frac9{64ab}$. Since
$F(k)\le\frac{12}{11}$ by the bound just proved,
\begin{equation}\label{eq:gap}
  0<F(k)F(m)-H(k,m)<\Big(\frac7{40}+\frac{12}{11}\cdot\frac9{64}\Big)\frac1{ab}<\frac1{3ab}.
\end{equation}
As $F\ge1$ and $F(n)\le1+\frac1{19}$, $1+V>F(n)-\frac{20}{57ab}$, and $F(n)>1+\alpha_1/(n+\frac32)=1+1/(8n+12)$. Hence
\[
  nV>\frac n{8n+12}-\frac{20\,n}{57\,km}>\frac18-\frac3{16n}-\frac{20}{57\kappa}>\frac18-\frac1{2\kappa},
\]
using $\frac1n\le\frac1{4\kappa}$ in the last step.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(d) and Corollary~\ref{cor:conc}]
Part (d) follows from (a) and Lemma~\ref{lem:chi}(b), with upper bounds for the $\psi$'s in the denominator and lower
bounds in the numerator, and the reverse. For the simple forms,
$(k+c)(n-k+c)/(n+\frac12)<\kappa(1+c/k)(1+c/(n-k))\le\kappa(1+c)^2$ and $(2/\pi)^{1/4}(1+c)^{-1/2}=0.69822\ldots$; and
$(k+\frac12)(n-k+\frac12)/(n+c)>\kappa n/(n+c)$ with $(2/\pi)^{1/4}=0.89324\ldots$. The tail bound is Chebyshev's
inequality with part (c). With $\theta=\frac12$, outside a single event of probability less than $4/(8n+3)<1/(2n)$
we have $X\ge\frac12\cdot0.698\,\kappa^{-1/4}$ and $X\le\frac32\cdot0.89325\,(1+c/n)^{1/4}\kappa^{-1/4}$. The limits
follow from (c), (d) and Lemma~\ref{lem:chi}(b).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(e)]
Let $k\le m$ and let $k\to\infty$; constants in $O$ are absolute. Since $F(n)=1+\frac1{8(n+3/2)}+\frac9{128(n+3/2)(n+5/2)}+O(n^{-3})$,
$F(n)=1+\frac1{8n}-\frac{15}{128n^2}+O(n^{-3})$. In $F(k)F(m)-H(k,m)=\sum_{i\ge1}(\alpha_iF(k)-c_i)/(b)_i$ the term $i=1$ is
$\frac1{2b}\sum_jj^2\alpha_j/(a)_j=\frac1{16ab}+O(\frac1{a^2b})$. The term $i=2$ is $O(\frac1{ab^2})$, because
$c_2\ge k(k-1)\alpha_2/(a(a+1))=\alpha_2-O(\frac1a)$ and $F(k)=1+O(\frac1a)$, and the terms $i\ge3$ add up to $O(b^{-3})$. So
the difference is $\frac1{16km}+O(\frac1{k^2m})$, and dividing by $F(k)F(m)=1+O(\frac1k)$ and multiplying by $F(n)$
changes it only within the error. Hence
$V=\frac1{8n}-\frac{15}{128n^2}-\frac1{16km}+O(\frac1{k^2m})$; multiply by $n=km/\kappa$.
\end{proof}

When $k$ or $n-k$ stays bounded, $\kappa$ is bounded and the lower bound in (c) says little. The limit of
$n\Var X/(\E X)^2$ for fixed $k$ is in Remark~\ref{rem:numerics}; the fixed-dimension central limit theorems apply there, by
duality, along subsequences in which $\min(k,n-k)$ is fixed.

\begin{table}[t]
\centering
\caption{Exact values from Theorem~\ref{thm:main}(a) and (b). By part (c) the last column lies between $0$ and
$\frac12$; by part (e) it tends to $\frac1{16}+\frac{15}{128}\frac kn(1-\frac kn)$, which is $0.0918$ at $n=2k$ and
$0.0845$ at $n=4k$.}\label{tab:moments}
\begin{tabular}{rrcccc}
\toprule
$k$ & $n$ & $\E X$ & $\kappa^{1/4}\,\E X$ & $n\Var X/(\E X)^2$ & $\kappa(\frac18-n\Var X/(\E X)^2)$\\
\midrule
10 & 20 & 0.5863 & 0.8767 & 0.1057 & 0.0965 \\
10 & 40 & 0.5325 & 0.8812 & 0.1132 & 0.0883 \\
30 & 60 & 0.4511 & 0.8877 & 0.1187 & 0.0940 \\
30 & 120 & 0.4083 & 0.8892 & 0.1212 & 0.0860 \\
100 & 200 & 0.3353 & 0.8916 & 0.1231 & 0.0925 \\
100 & 400 & 0.3031 & 0.8920 & 0.1239 & 0.0850 \\
300 & 600 & 0.2551 & 0.8927 & 0.1244 & 0.0920 \\
300 & 1200 & 0.2305 & 0.8928 & 0.1246 & 0.0846 \\
1000 & 2000 & 0.1889 & 0.8931 & 0.1248 & 0.0919 \\
1000 & 4000 & 0.1707 & 0.8931 & 0.1249 & 0.0845 \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Numerical checks]\label{rem:numerics}
The ancillary script \texttt{moments.py} checks Lemma~\ref{lem:chi}(a) for $1\le m\le3000$ and (b) for $0\le j\le3000$
and $j=10^4,\dots,10^{12}$ in 40-digit arithmetic; checks parts (c) and (d) and the symmetry of the moments on all 19{,}900 pairs with
$n\le200$ and on nine larger pairs, with no violation; and compares parts (a) and (b) with Monte Carlo over 2{,}000 to
20{,}000 Gaussian matrices, with every minor enumerated, at $(k,n)=(2,5),(3,6),(3,8),(4,8),(5,10)$, where the sample
mean and second moment lie within $1.4$ standard errors of the formulas. The script \texttt{variance.py} checks
Proposition~\ref{prop:series}, Lemma~\ref{lem:compare} and the inequality \eqref{eq:gap} in 40-digit arithmetic at
49 pairs, and part (c) in double precision on all 90{,}000 pairs $1\le k\le n/2$, $n\le600$, where
$\kappa(\frac18-n\Var X/(\E X)^2)$ lies between $0.052$ and $0.097$. These computations are not used in the proofs.

For fixed $k$ and $n\to\infty$, the probability that $B$ and $B'$ share exactly one element is $k^2/n+O_k(n^{-2})$,
and that they share two or more is $O_k(n^{-2})$. Since $\psi(n-k+1)/\psi(n+1)=1-k/(2n)+O_k(n^{-2})$ by Stirling's
formula, parts (a) and (b) give
\[
  n\,\frac{\Var X}{(\E X)^2}\;\longrightarrow\;k^2\Big(\frac{\psi(k+1)}{\psi(k)}-1\Big)-\frac k2
  =k\,\psi(k+1)^2-k^2-\frac k2 ,
\]
which equals the ratio $\sigma^2/\mu^2$ of the variance and centering parameters of the limiting normal law in
\cite[Remark~2.1 and the cube case after it]{ProchnoThaeleTuchel2024}. Since $\psi(k+1)^2=k+\frac12+\frac1{8k}+O(k^{-2})$, again by Stirling's
formula, this limit tends to $1/8$ as $k\to\infty$. At $n=400k$ the exact values for $k=2,5,10,30$ ($0.09273$,
$0.11156$, $0.11840$, $0.12286$) are within $3\cdot10^{-4}$ of the respective limits $0.092958$, $0.111654$,
$0.118452$, $0.122877$, all below $\frac18$ as part (c) requires.
\end{remark}

\section{The central limit theorem}\label{sec:clt}

Keep $m=n-k$ and put $p=k/n$. Changing $V$ to $V^\perp$ changes $P$ to $I-P$ and $S$ to $S+n-2k$, and leaves $X$ unchanged.

\begin{lemma}\label{lem:cov}
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item $\displaystyle\E S=\frac{k(k+2)}{n+2}$,\ \ $\displaystyle\Var S=\frac{8\,k(k+2)\,m(m+2)}{(n+1)(n+2)^2(n+4)(n+6)}$.
\item $\displaystyle\frac{\Cov(X,S)}{\E X}=-\frac{km}{(n+1)(n+2)(n+3)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Each $h_i$ has the $\mathrm{Beta}(\frac k2,\frac m2)$ law, so
$\E h_i^r=\prod_{l=0}^{r-1}\frac{k+2l}{n+2l}$, which gives $\E S$. For two indices, take $Q$ uniform on the $k\times n$ matrices with
orthonormal rows, and condition on its first column, of squared length $h=h_1$. A rotation of the rows, which does not
change $P$, makes this column $\sqrt h\,e_1$. The other columns form a $k\times(n-1)$ matrix $\tilde Q$ with $\tilde Q\tilde Q^{\mathsf T}=I-h\,e_1e_1^{\mathsf T}$, so
$\tilde Q=(I-h\,e_1e_1^{\mathsf T})^{1/2}Q'$ where $Q'$ has orthonormal rows and, by invariance under rotations of the last $n-1$ coordinates, is uniform
given $h$. Its first column is $\sqrt R\,\theta$ with $R\sim\mathrm{Beta}(\frac k2,\frac{m-1}2)$ ($R=1$ if $m=1$) and $\theta$ an independent uniform unit
vector of $\R^k$. So $h_2=R(1-h\theta_1^2)$, and
\[
  \E[h_2^2\mid h_1=h]=\frac{k(k+2)}{(n-1)(n+1)}\Big(1-\frac{2h}k+\frac{3h^2}{k(k+2)}\Big).
\]
Now $\Var S=n\,\E h_1^4+n(n-1)\,\E[h_1^2h_2^2]-(\E S)^2$, a rational function of $k$ and $n$ which simplifies to the one stated.

(b) Fix $B$. By symmetry in the coordinates,
\[
  \E[XS]/\E X=\E[|\det Q_B|\,S]/\E|\det Q_B| .
\]
Let $i\in B$. Almost surely $V$ has an orthonormal basis
consisting of $Pe_i/|Pe_i|$, whose $i$-th coordinate is $\sqrt{h_i}$, and a basis of $V'=V\cap e_i^\perp$. With this basis
the $i$-th column of $Q$ has the single nonzero entry $\sqrt{h_i}$, so $|\det Q_B|=\sqrt{h_i}\,|\det Q'_{B\setminus i}|$ with $Q'$ the matrix of $V'$. By
invariance under the rotations that fix $e_i$, $V'$ is uniform in $e_i^\perp$ and independent of $h_i$. Hence weighting by $|\det Q_B|$ changes the law of $h_i$ from
$\mathrm{Beta}(\frac k2,\frac m2)$ to $\mathrm{Beta}(\frac{k+1}2,\frac m2)$, under which $\E h_i^2=\frac{(k+1)(k+3)}{(n+1)(n+3)}$. For $i\notin B$, $|\det Q_B|$ is the
absolute minor of $V^\perp$ on the complement of $B$ \cite{McMullen1984}, so in the same way $1-h_i$ becomes
$\mathrm{Beta}(\frac{m+1}2,\frac k2)$, and $\E h_i^2=\frac{k(k+2)}{(n+1)(n+3)}$. Therefore
\begin{align*}
  \frac{\E[XS]}{\E X}-\E S&=\frac{k(k+1)(k+3)+m\,k(k+2)}{(n+1)(n+3)}-\frac{k(k+2)}{n+2}\\
  &=-\frac{km}{(n+1)(n+2)(n+3)} .\qedhere
\end{align*}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:clt}(a)]
The sign is that of the covariance. By Theorem~\ref{thm:main}(c), $(\E X)^2/\Var X>8n+3$, so Lemma~\ref{lem:cov} gives
\[
  \rho^2>(8n+3)\,\frac{(\Cov(X,S)/\E X)^2}{\Var S}
  =\frac{km}{(k+2)(m+2)}\cdot\frac{(n+4)(n+6)(8n+3)}{8(n+1)(n+3)^2},
\]
and the last factor exceeds $1$, since its numerator minus its denominator is $27n^2+102n$.
\end{proof}

\subsection*{The Laplacian}
Let $V=OV_0$ with $V_0$ fixed and $O$ uniform on $SO(n)$. For $a<b$ let $\Omega_{ab}$ be the antisymmetric matrix with entry
$1$ at $(a,b)$ and $-1$ at $(b,a)$, and for a smooth function $f$ of $P$ let $f_{ab}$ be the derivative of
$f(e^{t\Omega_{ab}}Pe^{-t\Omega_{ab}})$ at $t=0$. Put
$\Delta f=\sum_{a<b}f_{ab,ab}$ and $\langle\nabla f,\nabla g\rangle=\sum_{a<b}f_{ab}\,g_{ab}$. The law of $P$ is invariant under rotations, so
$\E[g\,\Delta f]=-\E\langle\nabla f,\nabla g\rangle$. We use three facts.

(i) If $M$ is the symmetric matrix of partial derivatives of $f$, so that $df=\tr(M\,dP)$, then $f_{ab}=\tr(M[\Omega_{ab},P])=-2[P,M]_{ab}$. Hence
$|\nabla f|^2=2\,\|[P,M]\|^2$, in the Frobenius norm.

(ii) $\Delta$ acts on an irreducible representation of $SO(n)$ with highest weight $\lambda$ as multiplication by
$-\sum_i\lambda_i(\lambda_i+n-2i)$ \cite[Chapter~V]{Knapp2002}, which is at most $-(n-1)$ unless $\lambda=0$. So
$\Var f\le\E|\nabla f|^2/(n-1)$.

(iii) $\Delta S=-4(n+2)(S-\E S)$. Indeed $\sum_{a<b}\Omega_{ab}^2=-(n-1)I$ and
$\sum_{a<b}\Omega_{ab}P\,\Omega_{ab}=P-kI$, so $\Delta P=-2nP+2kI$. By (i) with $M=e_ie_i^{\mathsf T}$,
$|\nabla h_i|^2=4h_i(1-h_i)$. So $\Delta(h_i^2)=2h_i\Delta h_i+2|\nabla h_i|^2=-4(n+2)h_i^2+4(k+2)h_i$, and one sums over $i$.

By (i) with $M=2\,\mathrm{diag}(h)$,
\begin{equation}\label{eq:G}
  |\nabla S|^2=8\sum_{i,j}P_{ij}^2(h_i-h_j)^2=16\,G,\qquad G=\sum_ih_i^3-\sum_{i,j}P_{ij}^2h_ih_j ,
\end{equation}
because $\sum_jP_{ij}^2=h_i$. By (iii), $16\,\E G=-\E[S\,\Delta S]=4(n+2)\Var S$.

\begin{lemma}\label{lem:G}
There is an absolute constant $C$ with $\Var G\le C\,(\E G)^2/n$ for all $1\le k<n$.
\end{lemma}

\begin{proof}
By \eqref{eq:G}, $G$ does not change when $P$ is replaced by $I-P$, so let $k\le m$. Below $C$ is an absolute constant that may change from line to line. By
Lemma~\ref{lem:cov}(a),
\[
  \E G=\frac{2k(k+2)m(m+2)}{(n+1)(n+2)(n+4)(n+6)}\ge\frac{k^2\,n}{2(n+1)(n+2)(n+6)}\ge\frac{p^2}{24},
\]
as $m\ge n/2$ and $n\ge2$. Put $\delta_i=h_i-p$, $D=\mathrm{diag}(\delta_i)$, $v_i=\sum_jP_{ij}^2\delta_j$ and $W=\mathrm{diag}(v_i)$. The matrix of partial derivatives of $G$ is
\[
  M=3H^2-2HPH-2\,\mathrm{diag}\Big(\sum_jP_{ij}^2h_j\Big),\qquad H=\mathrm{diag}(h_i)=pI+D .
\]
Here $\sum_jP_{ij}^2h_j=p\,h_i+v_i$, and $[P,PD+DP]=[P,D]$ because $P^2=P$. Multiples of $I$ and of $P$ commute with $P$, so
\[
  [P,M]=2p\,[P,D]+3\,[P,D^2]-2\,[P,DPD]-2\,[P,W].
\]
For symmetric $K$, $\|[P,K]\|^2=2\|PK(I-P)\|^2\le2\|PK\|^2$, and $\|P\,\mathrm{diag}(x)\|^2=\sum_ih_ix_i^2$. Let
$a=\sum_ih_i\delta_i^2$ and $b=\sum_ih_i\delta_i^4$. Then $\|PD\|^2=a$ and $\|PD^2\|^2=b$. Next, $\|PDPD\|^2\le\|DPD\|^2=\sum_{i,j}P_{ij}^2\delta_i^2\delta_j^2\le b$, by
$2\delta_i^2\delta_j^2\le\delta_i^4+\delta_j^4$. Finally $v_i^2\le h_i\sum_jP_{ij}^2\delta_j^2$ by Cauchy--Schwarz, and $h_i^2\le2p^2+2\delta_i^2$, so
\[
  \|PW\|^2=\sum_ih_iv_i^2\le\sum_{i,j}P_{ij}^2h_i^2\delta_j^2\le2p^2a+2b .
\]
So $\|[P,M]\|^2\le C(p^2a+b)$, and by (i) and (ii), $\Var G\le C(p^2\,\E a+\E b)/n$.

It remains to bound $\E a$ and $\E b$. Let $U\sim\chi_k^2$ and $U'\sim\chi^2_m$ be independent and $R=U+U'$. Then $h=U/R$ has the law of $h_i$
and is independent of $R$, and $U-pR=R\,(h-p)$. So for $r=2,4$,
\[
  \E(h-p)^{2r}=\frac{\E(U-pR)^{2r}}{\E R^{2r}}\le\frac{C\,(k^r+p^{2r}n^r)}{n^{2r}}\le C\Big(\frac pn\Big)^r ,
\]
since the $2r$-th central moment of $\chi^2_j$ is at most $Cj^r$, $U-pR=(U-k)-p(R-n)$, and $p\le1$. Also $\E h^2\le3p^2$. By Cauchy--Schwarz
$\E a\le n(\E h^2)^{1/2}(\E\delta_1^4)^{1/2}\le Cp^2$ and $\E b\le n(\E h^2)^{1/2}(\E\delta_1^8)^{1/2}\le Cp^3/n\le Cp^4$, as $1/n\le p$. Hence $\Var G\le Cp^4/n\le C(\E G)^2/n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:clt}(b) and (c)]
Let $Y=(S-\E S)/\sqrt{\Var S}$, and let $f$ be continuously differentiable with bounded derivative. By (iii), integration by parts and \eqref{eq:G},
\[
  \E[Y f(Y)]=-\frac{\E[f(Y)\,\Delta Y]}{4(n+2)}=\frac{\E[f'(Y)\,|\nabla Y|^2]}{4(n+2)}=\E\Big[f'(Y)\,\frac G{\E G}\Big].
\]
This is the argument of \cite{Meckes2009}. For a function $g$ with Lipschitz constant $1$, the bounded solution of $f'(y)-yf(y)=g(y)-\E g(Z)$ satisfies
$|f'|\le\sqrt{2/\pi}$ \cite[Lemma~2.5]{Ross2011}, so by Lemma~\ref{lem:G}
\[
  \dW(Y,Z)\le\sqrt{\frac2\pi}\;\E\Big|1-\frac G{\E G}\Big|\le\frac C{\sqrt n} .
\]
This is the second bound in (b). The law of $Z$ is symmetric, so it also holds for $-Y$. Let $X^*=(X-\E X)/\sqrt{\Var X}$. Then
\[
  \E(X^*+Y)^2=2(1-|\rho|)\le2(1-\rho^2)<\frac{4(n+2)}{(k+2)(m+2)}<\frac4{k+2}+\frac4{m+2}
\]
by part (a), so $\dW(X^*,-Y)\le(8/\min(k,m))^{1/2}$, and the first bound follows by the triangle inequality.

For (c), it is enough that every sequence of $n$ has a subsequence along which the convergence holds. Pass to one along which $\min(k,n-k)$ tends to infinity, where (b) applies, or it
is constant. In the second case, since $X_{k,n}$ and $X_{n-k,n}$ have the same law, $k$ may be taken constant. For $k>1$ the claim is Theorem~1.1 of \cite{PaourisPivovarovZinn2014}.
For $k=1$, $X$ is the sample mean of $|g_i|$ divided by the square root of the sample mean of $g_i^2$
for independent standard normals $g_1,\dots,g_n$. Put $\mu=\sqrt{2/\pi}$. By the delta method
$\sqrt n\,(X-\mu)$ converges in law to a centred normal variable of variance $1-3/\pi$, since the linear term is
$|g_i|-\mu-\mu(g_i^2-1)/2$. By Theorem~\ref{thm:main}(a) and Stirling's formula
$\E X=\mu+O(n^{-1})$, and $n\Var X\to1-3/\pi$ by Remark~\ref{rem:numerics}. The last
statement follows because $8n\Var X/(\E X)^2\to1$ by Theorem~\ref{thm:main}(c).
\end{proof}

\begin{remark}
By Lemma~\ref{lem:cov}, the best linear approximation of $X/\E X-1$ by $S-\E S$ has slope
\[
  \frac{\Cov(X,S)}{\E X\,\Var S}=-\frac{(n+2)(n+4)(n+6)}{8(k+2)(n-k+2)(n+3)} .
\]
So when $k$ and $n-k$ are large, $X/\E X\approx1-\frac{n^2}{8k(n-k)}\,(S-\E S)$: the projected cube is small when the unit
vectors have projections of unequal lengths. The $O(n^{-1/2})$ upper bound for the standardized $S$ has the same order as the bound in
Theorem~\ref{thm:clt}(b) when $k/n$ stays away from $0$ and $1$, and decays faster when
$\min(k,n-k)=o(n)$. We do not know the true order for $X$.

The script \texttt{clt.py} checks Lemma~\ref{lem:cov} symbolically from the conditional moments above, and the bound in Theorem~\ref{thm:clt}(a) in double precision on all
$40{,}000$ pairs $1\le k\le n/2$, $n\le400$; for example $\rho^2=0.923$, $0.980$ and $0.995$ at $(k,n)=(10,20)$, $(50,100)$ and
$(200,400)$. In simulations it finds the covariance within $1.6$ standard errors of the formula at six pairs with every minor enumerated, and $n\Var G/(\E G)^2$ between $1.6$ and $19$ at six pairs with $n\le400$,
largest for small $k$. At $(7,14)$ the sample skewness of $X$ is about $-0.4$, so at such sizes the normal approximation is still rough. These computations are not used in the proofs.
\end{remark}

\section{Application: exact sampling of bases}\label{sec:sampler}

Let $A$ be a real $k\times n$ matrix of rank $k$ and $Z(A)=\sum_B|\det A_B|$, the volume of the zonotope generated by
its columns \cite{Shephard1974}. The in-order sampler of \cite{GuetzZonotope2026} draws a $k$-subset $B$ with
probability exactly $|\det A_B|/Z(A)$ by acceptance and rejection; for positive column weights $w$ each proposal is
accepted with probability $Z(A)/u_w(A)$, where
\[
  u_w(A)^2=e_k(w)\,\det(A\,\mathrm{diag}(w)^{-1}A^{\mathsf T})
\]
and $e_k$ is the $k$-th elementary symmetric polynomial. For uniform weights $u_1(A)^2=N\det(AA^{\mathsf T})$, so by
Lemma~\ref{lem:gauss} the acceptance rate is exactly $X$ evaluated at the row space of $A$; the inequality $Z\le u_1$ is
the bound of Chakerian and Filliman.

\begin{corollary}\label{cor:sampler}
Let $A$ be a $k\times n$ matrix with independent standard Gaussian entries. Outside an event of probability less than
$1/(2n)$, the sampler with uniform weights accepts with probability at least $0.349\,\kappa^{-1/4}$, so that the
expected number of proposals per exact sample, for that matrix, is at most $2.87\,\kappa^{1/4}$.
\end{corollary}

\begin{proof}
Corollary~\ref{cor:conc} applied to the row space of $A$, which is uniform by Lemma~\ref{lem:gauss};
$1/0.349<2.87$.
\end{proof}

\begin{proposition}\label{prop:optimal}
For every real $k\times n$ matrix $A$ whose $k$-minors are all nonzero, $u_w(A)$ attains its minimum over $w>0$, and
the acceptance rate at a minimiser is at least the uniform-weight rate $X$. In particular Corollary~\ref{cor:sampler}
holds for minimising weights.
\end{proposition}

\begin{proof}
With $x=\log w$ and $x_B=\sum_{i\in B}x_i$, the Cauchy--Binet formula gives
$\log u_w^2=\log\sum_Be^{x_B}+\log\sum_Be^{-x_B}(\det A_B)^2$, which is unchanged when a constant is added to every
$x_i$. On $\sum_ix_i=0$ it is at least $\max_Bx_B-\min_Bx_B+\log\min_B(\det A_B)^2$. Choosing two $k$-sets that share
$k-1$ indices and differ in an index where $x$ is largest and one where it is smallest shows
$\max_Bx_B-\min_Bx_B\ge\max_ix_i-\min_ix_i$. So the function tends to infinity on that hyperplane, and being continuous
it attains its minimum, which is at most its value at $w=1$.
\end{proof}

A Gaussian matrix has all minors nonzero almost surely. The function minimised is a sum of two log-sum-exp functions of
linear forms in $x$, hence convex, so a local minimum is global; we approximate it by quasi-Newton iteration, as
in \cite{GuetzZonotope2026}. Corollary~\ref{cor:sampler} and Proposition~\ref{prop:optimal} give lower bounds only; Section~\ref{sec:weights} finds the limit of the optimised rate for random row spaces.
Corollary~\ref{cor:sampler} also bounds the cost for most matrices only; Theorem~\ref{thm:cost} gives its average over matrices.

\begin{table}[t]
\centering
\caption{The sampler on random matrices: means over three matrices per row of the estimated acceptance rates with
uniform and with optimised weights, the exact mean $\E X$ of the uniform rate (Gaussian rows), the optimised rate
times $\kappa^{1/4}$, and the smallest of the three pooled effective sample fractions of 400 importance draws with optimised
weights. $Z_U$: columns in uniformly random directions with lengths uniform on $[0,100]$.}\label{tab:sampler}
\begin{tabular}{lrrccccc}
\toprule
family & $n/k$ & $k$ & uniform & $\E X$ & optimised & $\kappa^{1/4}\cdot$optimised & ESS\\
\midrule
Gaussian & 2 & 25 & 0.476 & 0.472 & 0.607 & 1.140 & 0.970 \\
Gaussian & 2 & 100 & 0.342 & 0.335 & 0.431 & 1.147 & 0.964 \\
Gaussian & 2 & 200 & 0.283 & 0.282 & 0.361 & 1.142 & 0.959 \\
Gaussian & 2 & 400 & 0.237 & 0.237 & 0.304 & 1.144 & 0.957 \\
Gaussian & 4 & 25 & 0.422 & 0.427 & 0.544 & 1.132 & 0.961 \\
Gaussian & 4 & 100 & 0.298 & 0.303 & 0.390 & 1.148 & 0.953 \\
Gaussian & 4 & 300 & 0.231 & 0.231 & 0.297 & 1.151 & 0.951 \\
$Z_U$ & 2 & 25 & 0.051 & -- & 0.619 & 1.164 & 0.970 \\
$Z_U$ & 2 & 100 & 1.1e-05 & -- & 0.444 & 1.180 & 0.962 \\
$Z_U$ & 2 & 400 & 5.7e-21 & -- & 0.320 & 1.202 & 0.955 \\
$Z_U$ & 4 & 300 & 1.8e-18 & -- & 0.300 & 1.161 & 0.946 \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Observations]\label{rem:observed}
Table~\ref{tab:sampler} reports runs of the implementation of \cite{GuetzZonotope2026} on 78 matrices ($k=25$ to $400$ at
$n/k=2$ and $25$ to $300$ at $n/k=4$; the ancillary file \texttt{scaling\_table.py} lists every row). The acceptance rates are estimates,
computed from the same estimate of $Z$ for both weightings. Observations (ii) and (iii) are not proved here.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item On Gaussian matrices the three-run means of the optimised rate times $\kappa^{1/4}$ range from $1.132$ to
$1.151$ over all thirteen Gaussian rows (the table prints seven), close to the limit $(2e/\pi)^{1/4}\approx1.147$ of Theorem~\ref{thm:weights}.
\item On $Z_U$ the mean uniform-weight rate falls to about $5.7\cdot10^{-21}$ at $k=400$, while the three-run means
of the optimised rate times $\kappa^{1/4}$ range from $1.150$ to $1.202$ over the thirteen rows.
Theorem~\ref{thm:main} says nothing about this family.
\item The empirical effective sample fraction of the 400 importance draws with optimised weights is at least $0.946$
in every run. The acceptance rate is a lower bound for the population effective sample fraction
\cite{GuetzZonotope2026}; the empirical fractions here lie far above it.
\end{enumerate}
\end{remark}

\begin{remark}
By Lemma~\ref{lem:gauss}, $Z(G)=|\det L|\sqrt N X$ for Gaussian $G$, with $|\det L|$ and $X$ independent. Here
$\log|\det L|=\sum_i\log L_{ii}$ is a sum of independent terms with $\Var\log\chi_m=\frac1{2m}+O(m^{-2})$,
$m=n-k+1,\dots,n$, so $\Var\log|\det L|$ tends to $\frac12\log\frac1{1-k/n}>0$ when $k/n$ is fixed. Concentration of
$X$ therefore does not by itself give relative concentration of $Z(G)$: the factor $|\det L|$ keeps a logarithmic
variance of order one. The ratio $Z/u_1=X$ removes exactly this factor.
\end{remark}

\section{The best weights for a random matrix}\label{sec:weights}

For positive weights $w$ let $R_w=Z(A)/u_w(A)$ be the acceptance rate of the sampler, so that $R_w=X$ for uniform weights. Multiplying $A$ on the left by an invertible matrix
does not change $R_w$, so $R_w$ depends only on $w$ and the row space of $A$. As before $h_i$ is the squared length of the
projection of the $i$-th unit vector onto the row space, and $p=k/n$.

\begin{theorem}\label{thm:weights}
Let the row space of $A$ be a uniformly random $k$-dimensional subspace of $\R^n$; for instance, let $A$ have independent standard
Gaussian entries. As $k$ and $n-k$ both tend to infinity,
\[
  \frac{\max_wR_w}{X}\longrightarrow e^{1/4}\qquad\text{and}\qquad
  \kappa^{1/4}\max_wR_w\longrightarrow\Big(\frac{2e}\pi\Big)^{1/4}\approx1.147
\]
in probability. Both limits also hold with $\max_wR_w$ replaced by the acceptance rate for the explicit weights
\[
  w_i=e^{\xi_i},\qquad \xi_i=\max\Big(-\frac12,\,\min\Big(\frac12,\,\frac{h_i-p}{2p(1-p)}\Big)\Big).
\]
\end{theorem}

So for large $k$ and $n-k$ the best weights multiply the expected number of proposals under uniform weights by a factor close to $e^{-1/4}\approx0.779$, and weights
read off from the diagonal of the projection matrix do asymptotically as well as a numerical minimiser; for every row space they do at least as well as uniform weights (Proposition~\ref{prop:explicit}). The growth assumption cannot simply be dropped: for $k=1$ the
weights $w_i=|A_{1i}|$ give $R_w=1$, and $1/X\to\sqrt{\pi/2}=1.253\ldots$, which is not $e^{1/4}=1.284\ldots$. Corollary~\ref{cor:fixedk} gives the limit for every fixed $k$.

\subsection*{Set-up}
Let $A=Q$ have orthonormal rows, with columns $Q_i$, and write $m=n-k$, $q=1-p=m/n$, so $\kappa=npq$. For $x\in\R^n$ and weights $w=e^x$ put $\Phi(x)=\log(u_w(Q)^2/N)$. Then
$R_w=X\,e^{-\Phi(x)/2}$, $\Phi(0)=0$, and
\[
  \Phi(x)=\log\E_B\big[e^{x_B}\big]+b(x),\qquad b(x)=\log\det\big(Q\,\mathrm{diag}(e^{-x_i})\,Q^{\mathsf T}\big),
\]
where $B$ is a uniform $k$-subset of $[n]$ and $x_B=\sum_{i\in B}x_i$. Adding a constant to all $x_i$ does not change $\Phi$. We show that
\begin{equation}\label{eq:goal}
  \min_x\Phi(x)\to-\tfrac12\quad\text{and}\quad\Phi(\xi)\to-\tfrac12\quad\text{in probability.}
\end{equation}
With Corollary~\ref{cor:conc} this gives the theorem. The minimum exists almost surely by Proposition~\ref{prop:optimal}.

The absolute minors of $V$ on $B$ and of $V^\perp$ on the complement of $B$ agree \cite{McMullen1984}, and
$e_k(w)=w_1\cdots w_n\,e_m(1/w)$. So passing from $V$ to $V^\perp$ changes $\Phi(x)$ to $\Phi(-x)$, and it changes
$h_i-p$, and with it $\xi$, to its negative. We may therefore assume $k\le m$, so $p\le\frac12\le q$, and let $k\to\infty$. Below
$C$ is an absolute constant (depending on $r$ where a power $r$ occurs) that may change from line to line, and $O_{\mathrm p}(a)$ is a random quantity whose ratio to $a$ is bounded in probability.

Put $\delta_i=h_i-p$ and $z_i=\delta_i/(2pq)$, so $\xi_i$ is $z_i$ truncated to $[-\frac12,\frac12]$, and let $y_i=e^{-\xi_i}-1$. Then
\begin{equation}\label{eq:trunc}
\begin{gathered}
  |\xi_i|\le|z_i|,\qquad |y_i|\le2|z_i|,\qquad |z_i-\xi_i|\le2z_i^2,\\
  |y_i+z_i|\le Cz_i^2,\qquad |y_i+\xi_i-\tfrac12\xi_i^2|\le|z_i|^3 .
\end{gathered}
\end{equation}

\emph{Moments.} For every integer $r\ge1$ and $i\ne j$,
\begin{equation}\label{eq:mom}
  \E h_i^r\le Cp^r,\quad \E|\delta_i|^{r}\le C\Big(\frac pn\Big)^{r/2},\quad \E|z_i|^r\le Ck^{-r/2},\quad \E P_{ij}^{2r}\le C\Big(\frac pn\Big)^r .
\end{equation}
The first holds because $\E h_i^r=\prod_{l<r}\frac{k+2l}{n+2l}$. The second is the moment bound at the end of the proof of Lemma~\ref{lem:G}, where the argument works for every even
power, and the third follows from it, as $q\ge\frac12$ and $np=k$. For the fourth, $Pe_i=h_ie_i+\sqrt{h_i(1-h_i)}\,s$ with $s$ a unit vector in $e_i^\perp$. By invariance under the rotations that fix $e_i$,
$s$ is uniform on the unit sphere of $e_i^\perp$ and independent of $h_i$, so $\E s_j^{2r}\le Cn^{-r}$.

Let $P^{\circ2}$ be the matrix with entries $P_{ij}^2$. Its $i$-th row sum is $h_i$.

\begin{lemma}\label{lem:had}
$\E\,\|P^{\circ2}\delta-p^2\delta\|^2\le Cp^2/n$, and $\beta=P^{\circ2}y+p^2\xi$ satisfies $\E\|\beta\|^2\le Cp/k$.
\end{lemma}

\begin{proof}
The $i$-th entry of $P^{\circ2}\delta-p^2\delta$ is $(h_i+p)\delta_i^2+\sum_{j\ne i}P_{ij}^2\delta_j$. The first term has second moment at most $Cp^4/n^2$ by \eqref{eq:mom}. The second is
$h_i(1-h_i)\sum_{j\ne i}s_j^2\delta_j$ with $s$ as above. Let $V'=V\cap e_i^\perp$ and let $P'$ be the projection onto $V'$. Since $Pe_i/\sqrt{h_i}=\sqrt{h_i}\,e_i+\sqrt{1-h_i}\,s$ is a unit vector of $V$ and
its orthogonal complement in $V$ is $V'$, we have $h_j=(1-h_i)s_j^2+P'_{jj}$ for $j\ne i$. Given $h_i$ and $s$, $V'$ is a uniform $(k-1)$-dimensional subspace of the $(n-2)$-dimensional
space $E=e_i^\perp\cap s^\perp$. Let $D=\mathrm{diag}(s_j^2)$ on $e_i^\perp$ and $\tau=\sum_js_j^4$. The projection of $D$ to $E$ has trace $1-\tau$, so
\[
  \E\Big[\sum_{j\ne i}s_j^2\delta_j\,\Big|\,h_i,s\Big]=(1-h_i)\,\tau+\frac{k-1}{n-2}\,(1-\tau)-p,
\]
which is at most $\tau+\frac1{n-2}$ in absolute value. For the conditional variance, choose an orthonormal basis of $E$ in which the compression of $D$ is diagonal, with entries $a_l$. Then
$\tr(P'D)=\sum_la_lg_l$ with $g_l$ the diagonal entries of $P'$ in this basis. They are exchangeable with constant sum, so their covariances are equal and the variance is at most
$\frac{n-2}{n-3}\Var(g_1)\sum_la_l^2\le C\,\frac p{n}\,\tau$, because $g_1$ has the $\mathrm{Beta}(\frac{k-1}2,\frac{m-1}2)$ law. Finally $\E\tau\le C/n$ and
$\E\tau^2\le C/n^2$, and $h_i$ is independent of $s$. So the second term has second moment at most $C\,\E h_i^2\,(n^{-2}+pn^{-2})\le Cp^2/n^2$. Summing over $i$ gives the first claim.

For the second, $\beta=P^{\circ2}(y+z)-(P^{\circ2}z-p^2z)+p^2(\xi-z)$. The middle term is $(2pq)^{-1}$ times the vector just bounded, so its expected squared norm is at most $C/n=Cp/k$.
The last has expected squared norm at most $Cp^4\,n\,k^{-2}=Cp^3/k$ by \eqref{eq:trunc} and \eqref{eq:mom}. By Cauchy--Schwarz, \eqref{eq:trunc}, H\"older's inequality and \eqref{eq:mom},
\[
  \E\,\|P^{\circ2}(y+z)\|^2\le C\sum_{i,j}\E\big[h_iP_{ij}^2z_j^4\big]\le C\Big(n^2\,p\,\frac pn\,k^{-2}+n\,p^3k^{-2}\Big)\le\frac{Cp}k,
\]
where the second summand is the contribution of $i=j$, with $P_{ii}=h_i$.
\end{proof}

\subsection*{The value at $\xi$ of a simpler function}
Let $\lambda(t)=\log(q+pe^t)$ and
\[
  F(x)=\sum_i\lambda(x_i)+b(x),\qquad \nu(t)=\lambda'(t)=\frac{pe^t}{q+pe^t} .
\]
Then $\nu(0)=p$ and $\lambda''=\nu(1-\nu)$, which lies between $e^{-3}pq$ and $e^3pq$ for $|t|\le1$, and $|\lambda'''|\le\lambda''$.

\begin{lemma}\label{lem:F}
Let $K=Q\,\mathrm{diag}(y)\,Q^{\mathsf T}$. Then $\|K\|_{\mathrm{op}}=O_{\mathrm p}(k^{-1/4})$, and $F(\xi)\to-\frac12$ in probability.
\end{lemma}

\begin{proof}
Let $\eta=k^{-1/4}$ and split $y=y'+y''$, where $y'$ keeps the entries with $|z_i|\le\eta$. Then $\|Q\,\mathrm{diag}(y')\,Q^{\mathsf T}\|_{\mathrm{op}}\le2\eta$, and
$\|Q\,\mathrm{diag}(y'')\,Q^{\mathsf T}\|^2\le\sum_ih_i(y''_i)^2\le4\eta^{-2}\sum_ih_iz_i^4$ in the Frobenius norm, whose expectation is at most $C\eta^{-2}np\,k^{-2}=Ck^{-1/2}$. This is the first claim.

We have $b(\xi)=\log\det(I+K)$, $\tr K=\sum_ih_iy_i$ and $\tr K^2=\sum_{i,j}P_{ij}^2y_iy_j=y^{\mathsf T}P^{\circ2}y$. By \eqref{eq:trunc} and \eqref{eq:mom}, $\E\|y\|^2\le Cn/k=C/p$ and
$\E\sum_i(h_i+p)|z_i|^3\le Ck^{-1/2}$. So, with Lemma~\ref{lem:had},
\begin{align*}
  \tr K&=-\sum_ih_i\xi_i+\tfrac12p\,\|\xi\|^2+O_{\mathrm p}(k^{-1/2}),\\
  \tr K^2&=-p^2\,y^{\mathsf T}\xi+y^{\mathsf T}\beta=p^2\|\xi\|^2+O_{\mathrm p}(k^{-1/2}) .
\end{align*}
Here $\E\,p^2\|\xi\|^2\le Cp$, so $\tr K^2=O_{\mathrm p}(1)$. When $\|K\|_{\mathrm{op}}\le\frac12$, $\log\det(I+K)=\tr K-\frac12\tr K^2+O(\|K\|_{\mathrm{op}}\tr K^2)$, so
\[
  b(\xi)=-\sum_ih_i\xi_i+\tfrac12\,pq\,\|\xi\|^2+O_{\mathrm p}(k^{-1/4}) .
\]
Also $\sum_i\lambda(\xi_i)=p\sum_i\xi_i+\frac12pq\|\xi\|^2+O_{\mathrm p}(k^{-1/2})$ by Taylor's formula. As $\delta_i=2pqz_i$, adding the two gives
\begin{align*}
  F(\xi)&=-2pq\sum_iz_i\xi_i+pq\,\|\xi\|^2+O_{\mathrm p}(k^{-1/4})\\
  &=-pq\,\|z\|^2+pq\,\|z-\xi\|^2+O_{\mathrm p}(k^{-1/4}),
\end{align*}
and $\E\,pq\|z-\xi\|^2\le C/k$. Finally $pq\|z\|^2=\|\delta\|^2/(4pq)$ and $\|\delta\|^2=S-k^2/n$. By Lemma~\ref{lem:cov}(a) the mean of $pq\|z\|^2$ is $\frac n{2(n+2)}$ and its variance is at most $C/n$. So
$pq\|z\|^2\to\frac12$ in probability.
\end{proof}

\subsection*{Lower bound}
Let $x\in\R^n$. The function $a\mapsto\sum_i\nu(x_i+a)$ increases from $0$ to $n$, so after adding a constant to all $x_i$, which does not change $\Phi(x)$, we may assume
$\sum_i\nu(x_i)=k$. Let $Y$ be a sum of independent Bernoulli variables with parameters $\nu(x_i)$. Then
\begin{equation}\label{eq:bern}
  \frac{\P(Y=k)}{\P(\mathrm{Bin}(n,p)=k)}=\E_B\big[e^{x_B}\big]\,\exp\Big(-\sum_i\lambda(x_i)\Big) .
\end{equation}
Both variables have mean $k$. Hoeffding \cite{Hoeffding1956} showed that among such sums with $n$ terms and mean $k$, $\P(Y\le k)$ is smallest when all parameters are equal; applied to $n-Y$, this holds for $\P(Y\ge k)$ too. Since
$\P(Y=k)=\P(Y\le k)+\P(Y\ge k)-1$, the ratio is at least $1$, so $\Phi(x)\ge F(x)$. Hence $\min\Phi\ge\inf F$.

By the Cauchy--Binet formula $b$ is the logarithm of a sum of exponentials of linear functions, hence convex. Its gradient at $\xi$ is $-\pi$, where
\[
  \pi_i=e^{-\xi_i}\,Q_i^{\mathsf T}(I+K)^{-1}Q_i
\]
is a diagonal entry of an orthogonal projection matrix, so $0\le\pi_i\le1$. Let $\nu_i=\nu(\xi_i)$. For every $t$,
\[
  \lambda(t)-\lambda(\xi_i)=\log\big(1-\nu_i+\nu_ie^{t-\xi_i}\big)\ge\pi_i\,(t-\xi_i)-\frac{(\pi_i-\nu_i)^2}{\nu_i(1-\nu_i)} .
\]
Indeed by Jensen's inequality the logarithm is at least $\pi_i(t-\xi_i)$ minus the relative entropy of the Bernoulli law with parameter $\pi_i$ with respect to the one with parameter $\nu_i$, and the relative entropy is at most the $\chi^2$-divergence, which is the last
term. Adding these inequalities to $b(x)\ge b(\xi)-\sum_i\pi_i(x_i-\xi_i)$ gives
\begin{equation}\label{eq:lower}
  \min\Phi\ \ge\ \inf F\ \ge\ F(\xi)-\frac{e^3}{pq}\,\sum_i(\pi_i-\nu_i)^2 .
\end{equation}

\begin{lemma}\label{lem:grad}
$\sum_i(\pi_i-\nu_i)^2=O_{\mathrm p}(p\,k^{-1/2})$.
\end{lemma}

\begin{proof}
Since $(I+K)^{-1}=I-K+K(I+K)^{-1}K$ and $Q_i^{\mathsf T}KQ_i=(P^{\circ2}y)_i$,
\[
  \pi_i=(1+y_i)\big(h_i-(P^{\circ2}y)_i+\gamma_i\big),\qquad 0\le\gamma_i\le e^{1/2}|KQ_i|^2,
\]
because $I+K=Q\,\mathrm{diag}(e^{-\xi_i})\,Q^{\mathsf T}\ge e^{-1/2}I$. By \eqref{eq:trunc},
\begin{align*}
  (1+y_i)\,h_i&=p+2pq\,\xi_i-p\,\xi_i+O\big((p+h_i)z_i^2\big),\\
  -(1+y_i)\,(P^{\circ2}y)_i&=p^2\xi_i+O\big(p^2z_i^2+|\beta_i|\big),
\end{align*}
and $2pq-p+p^2=pq$, while $\nu_i=p+pq\,\xi_i+O(p\,z_i^2)$. Hence
\[
  |\pi_i-\nu_i|\le C\big((p+h_i)z_i^2+|\beta_i|+|KQ_i|^2\big) .
\]
The squares of the first terms add up to at most $Cnp^2k^{-2}=Cp/k$ in expectation, and those of the second to at most $Cp/k$ by Lemma~\ref{lem:had}. For the third, $|KQ_i|^2\le\|K\|_{\mathrm{op}}^2h_i$, and also
$|KQ_i|^2\le|\mathrm{diag}(y)Pe_i|^2=\sum_jP_{ij}^2y_j^2$, so
\[
  \sum_i|KQ_i|^4\le\|K\|_{\mathrm{op}}^2\sum_{i,j}h_iP_{ij}^2y_j^2 .
\]
By H\"older's inequality and \eqref{eq:mom} the double sum has expectation at most $C(n^2p\frac pnk^{-1}+np^3k^{-1})\le Cp$, and $\|K\|^2_{\mathrm{op}}=O_{\mathrm p}(k^{-1/2})$ by Lemma~\ref{lem:F}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:weights}]
By \eqref{eq:lower} and Lemmas~\ref{lem:F} and~\ref{lem:grad}, $\min\Phi\ge-\frac12-o(1)$ with probability tending to $1$. Since $\min\Phi\le\Phi(\xi)$, it remains to show that $\Phi(\xi)\le F(\xi)+o(1)$ with
probability tending to $1$.

Choose $a$ with $\sum_i\nu(\xi_i+a)=k$. As $\nu$ increases and $\nu(0)=p$, $|a|\le\frac12$. By \eqref{eq:bern} for $x=\xi+a(1,\dots,1)$,
\[
  \log\E_B\big[e^{\xi_B}\big]=\log\frac{\P(Y=k)}{\P(\mathrm{Bin}(n,p)=k)}+\sum_i\lambda(\xi_i+a)-ka .
\]
The function $a\mapsto\sum_i\lambda(\xi_i+a)-ka$ is convex with derivative $0$ at this $a$, so the sum of the last two terms is at most $\sum_i\lambda(\xi_i)$. It remains to show that the ratio of probabilities tends to $1$ in probability. Let
$\sigma^2=\sum_i\nu(1-\nu)(\xi_i+a)$ be the variance of $Y$, which is at least $e^{-3}npq$ and so tends to infinity. The characteristic function of $(Y-k)/\sigma$ at $t$ is at most $e^{-2t^2/\pi^2}$ in absolute value for
$|t|\le\pi\sigma$, because $|1-\nu+\nu e^{iu}|^2=1-2\nu(1-\nu)(1-\cos u)$ and $1-\cos u\ge2u^2/\pi^2$ for $|u|\le\pi$. It converges to $e^{-t^2/2}$ by Lyapunov's theorem. So by dominated convergence in
$\sigma\,\P(Y=k)=\frac1{2\pi}\int_{-\pi\sigma}^{\pi\sigma}\E\,e^{it(Y-k)/\sigma}\,dt$,
\[
  \sigma\,\P(Y=k)\to\frac1{\sqrt{2\pi}}\qquad(\sigma\to\infty),
\]
uniformly in the parameters. The same holds for the binomial law, with variance $npq$. So it is enough that $\sigma^2/(npq)\to1$ in probability. By the bounds on $\lambda''$ and $\lambda'''$,
$|\sigma^2-npq|\le Cpq\,(\sum_i|\xi_i|+n|a|)$. From $\sum_i(\nu(\xi_i+a)-\nu(\xi_i))=-\sum_i(\nu(\xi_i)-p)$ we get $n|a|\le C\sum_i|\xi_i|$. As $\E\sum_i|\xi_i|\le Cnk^{-1/2}$, the claim follows. This proves \eqref{eq:goal}.
\end{proof}

\subsection*{Comparison with uniform weights}
The explicit weights never lose against uniform weights, for any row space and at any size.

\begin{proposition}\label{prop:explicit}
Let $1\le k<n$ and let $A$ be any real $k\times n$ matrix of rank $k$. With the weights $w_i=e^{\xi_i}$ of
Theorem~\ref{thm:weights}, computed from the row space of $A$, the acceptance rate satisfies $R_w\ge X$, with equality only
when $h_i=p$ for every $i$, that is, when the weights are uniform.
\end{proposition}

The proof rests on a bound for the first term of $\Phi$. Put $\zeta=1/(2\cosh\frac12)\approx0.443$.

\begin{lemma}\label{lem:esym}
Let $2\le k\le n-2$, $p=k/n$, and let $B$ be a uniform $k$-subset of $[n]$. For every $x\in[-\frac12,\frac12]^n$,
\[
  \log\E_B\big[e^{x_B}\big]-p\sum_ix_i\le\frac{\|x\|^2}{4(1+\zeta)}\le0.174\,\|x\|^2 .
\]
\end{lemma}

\begin{proof}
For $0\le t\le1$ put $w=e^{tx}$ and let $\varrho_i(t)$ be the probability that $i\in B'$ for a random $k$-subset $B'$ with
law proportional to $w_{B'}=\prod_{i\in B'}w_i$. Then $\frac d{dt}\log\E_B[e^{tx_B}]=\sum_ix_i\varrho_i(t)$, and since
$\sum_i\varrho_i(t)=k$,
\[
  \frac d{dt}\Big(\log\E_B\big[e^{tx_B}\big]-tp\sum_ix_i\Big)=\sum_ix_i\big(\varrho_i(t)-p\big)
  =\frac1n\sum_{i<j}(x_i-x_j)\big(\varrho_i(t)-\varrho_j(t)\big).
\]
Fix $i\ne j$, let $R=[n]\setminus\{i,j\}$, and let $e'_l$ be the $l$-th elementary symmetric polynomial of the weights $w_r$,
$r\in R$. Sorting the $k$-subsets by their intersection with $\{i,j\}$ gives
\[
  \varrho_i-\varrho_j=\frac{(w_i-w_j)\,e'_{k-1}}{e'_k+(w_i+w_j)\,e'_{k-1}+w_iw_j\,e'_{k-2}} .
\]
We claim that $\vartheta=e'_{k-2}e'_k/(e'_{k-1})^2\ge\zeta^2$. Choose a $(k-1)$-subset $T$ of $R$ with probability
$w_T/e'_{k-1}$, and let $U$ be the mean of $1/w_r$ over $r\in T$ and $U'$ the mean of $w_s$ over the $m-1$ indices
$s\in R\setminus T$, where $m=n-k$. Counting the pairs $(T,r)$ that give each $(k-2)$-subset $T\setminus\{r\}$, and the
pairs $(T,s)$ that give each $k$-subset $T\cup\{s\}$,
\[
  \E U=\frac{m\,e'_{k-2}}{(k-1)\,e'_{k-1}},\qquad\E U'=\frac{k\,e'_k}{(m-1)\,e'_{k-1}},
\]
so that $\vartheta=(1-\frac1k)(1-\frac1m)\,\E U\,\E U'$.
Also $\E(UU')=1$: the product $w_T\,w_s/w_r$ is $w_{T'}$ for $T'=T\setminus\{r\}\cup\{s\}$, and each $(k-1)$-subset $T'$
of $R$ arises from exactly $(k-1)(m-1)$ such triples $(T,r,s)$. All weights lie in $[e^{-1/2},e^{1/2}]$, so
$e^{-1}\le UU'\le e$, and on this interval the concave function $\sqrt y$ lies above its chord,
$\sqrt y\ge(y+1)/(e^{1/2}+e^{-1/2})$. Hence, by the Cauchy--Schwarz inequality,
\[
  \E U\,\E U'\ge\big(\E\sqrt{UU'}\big)^2\ge\Big(\frac2{e^{1/2}+e^{-1/2}}\Big)^2=4\zeta^2,
\]
and the claim follows from $(1-\frac1k)(1-\frac1m)\ge\frac14$.

By the inequality between arithmetic and geometric means, $e'_k+w_iw_je'_{k-2}\ge2\sqrt{w_iw_j\vartheta}\,e'_{k-1}$. Put
$u=t|x_i-x_j|/2$, so that $w_i/w_j=e^{\pm2u}$. Dividing numerator and denominator by $2\sqrt{w_iw_j}\,e'_{k-1}$,
\[
  |\varrho_i-\varrho_j|\le\frac{\sinh u}{\cosh u+\zeta}\le\frac u{1+\zeta} .
\]
The last inequality is $(1+\zeta)\sinh u\le u(\cosh u+\zeta)$, which follows for $0\le\zeta\le1$ from
$\sinh u\le u\cosh u$ and $2\sinh u\le u(\cosh u+1)$, the latter being $2\tanh\frac u2\le u$. As $\varrho_i-\varrho_j$ has the
sign of $x_i-x_j$, the derivative above is at most
\[
  \frac t{2n(1+\zeta)}\sum_{i<j}(x_i-x_j)^2\le\frac{t\,\|x\|^2}{2(1+\zeta)},
\]
because $\sum_{i<j}(x_i-x_j)^2=n\|x\|^2-(\sum_ix_i)^2$. Integrating over $0\le t\le1$ gives the bound, and
$1/(4(1+\zeta))<0.1733$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:explicit}]
By the set-up, $R_w=X\,e^{-\Phi(\xi)/2}$, and $\xi=0$ exactly when $h_i=p$ for every $i$. So it suffices to show that
$\Phi(\xi)<0$ when $\xi\ne0$. Passing from $V$ to $V^\perp$ changes $\Phi(x)$ to $\Phi(-x)$ and $\xi$ to $-\xi$, so
$\Phi(\xi)$ is the same for $V$ and $V^\perp$, and we may assume $p\le\frac12\le q$. Write $x=\xi$ and
$a(x)=\log\E_B[e^{x_B}]$, so that $\Phi=a+b$.

First, $\log\det M\le\tr(M-I)$ for every positive definite matrix $M$, because $\log\lambda\le\lambda-1$ for $\lambda>0$.
For $M=Q\,\mathrm{diag}(e^{-x_i})\,Q^{\mathsf T}$ we have $\tr M=\sum_ih_ie^{-x_i}$, and $\sum_ih_i=k$, so
$b(x)\le\sum_ih_i(e^{-x_i}-1)$. Here $h_i-p-2pq\,x_i=2pq\,(z_i-x_i)$, in the notation of the set-up, is zero or has the
sign of $x_i$, because $x_i$ is $z_i$ truncated to $[-\frac12,\frac12]$; and $e^{-x_i}-1$ has the opposite sign. Hence
\begin{equation}\label{eq:bexp}
  b(x)\le p\sum_i(1+2q\,x_i)\,(e^{-x_i}-1).
\end{equation}

\emph{Case $p\le\frac13$.} By Maclaurin's inequality $(e_k(w)/N)^{1/k}\le\frac1n\sum_iw_i$ for positive $w$, and
$\log y\le y-1$, we have $a(x)\le k\log(\frac1n\sum_ie^{x_i})\le p\sum_i(e^{x_i}-1)$. With \eqref{eq:bexp},
\[
  \Phi(x)\le p\sum_i(e^{x_i}-1)\big(1-(1+2q\,x_i)\,e^{-x_i}\big) .
\]
For $0<|s|\le\frac12$ we have $(e^s-1)/s\le2(e^{1/2}-1)<\frac43\le2q$, so $e^s-1-2qs$ has the sign opposite to $s$, and so has
$1-(1+2qs)e^{-s}=e^{-s}(e^s-1-2qs)$, while $e^s-1$ has the sign of $s$. So every term with $x_i\ne0$ is negative.

\emph{Case $n=2$.} Then $k=1$ and $p=q=\frac12$. Write $h=(\frac12+v,\frac12-v)$; then $x=(s,-s)$ with $s$ equal to $2v$
truncated to $[-\frac12,\frac12]$, so $s$ and $v$ have the same sign and $|s|\le2|v|$. Here $a(x)=\log\cosh s$ and
$b(x)=\log(h_1e^{-s}+h_2e^{s})=\log(\cosh s-2v\sinh s)$, so
\[
  e^{\Phi(x)}=1+\sinh s\,\cosh s\,(\tanh s-2v),
\]
which is less than $1$ for $s\ne0$, because $|\tanh s|<|s|\le2|v|$.

\emph{Case $\frac13<p\le\frac12$, $n\ge3$.} Then $k\ge2$, since $k=1$ would give $p=1/n\le\frac13$, and $m\ge k\ge2$.
Evaluating the integral shows that
\[
  s+(1+2qs)(e^{-s}-1)=-s^2\int_0^1(2q-1+t)\,e^{-ts}\,dt .
\]
Since $2q-1\ge0$ and $e^{-ts}\ge e^{-t/2}$ for $|s|\le\frac12$, \eqref{eq:bexp} gives
\[
  b(x)+p\sum_ix_i\le-L(p)\,\|x\|^2,\qquad L(p)=p\int_0^1(1-2p+t)\,e^{-t/2}\,dt .
\]
$L$ is a concave quadratic function of $p$, with $L(\frac13)>0.207$ and $L(\frac12)=2-3e^{-1/2}>0.180$, so $L(p)>0.180$ on
$[\frac13,\frac12]$. Lemma~\ref{lem:esym} gives $a(x)-p\sum_ix_i\le0.174\,\|x\|^2$, and adding,
$\Phi(x)\le-0.006\,\|x\|^2$, which is negative for $x\ne0$.

The three cases cover all $p\le\frac12$.
\end{proof}

The comparison is exact, not asymptotic. Proposition~\ref{prop:optimal} gives the same conclusion at a minimiser of
$u_w$, which has to be computed by iteration; the weights $e^{\xi_i}$ need only the diagonal of the projection matrix.

\begin{remark}
The script \texttt{optimal.py} minimises $\Phi$ numerically for $300$ random subspaces in all, $6$ to $60$ at each of eleven pairs from $(k,n)=(10,20)$ to $(480,640)$. Here numerical minima are the values returned by the quasi-Newton iteration. Their sample means lie between
$-0.516$ and $-0.488$. On average $\Phi(\xi)$ exceeds the minimum by $0.023$ at $(10,20)$, $0.0032$ at $(40,80)$ and $0.0003$ at $(400,800)$, and by at most $0.030$ at any of the pairs. In every case the returned value lies, within $10^{-9}$, between $\Phi(\xi)$ and the lower bound
$b(\xi)+\sum_i\pi_i\xi_i-\sum_iD(\pi_i\,\|\,p)$, where $D$ is the relative entropy of Bernoulli laws; this is the bound in \eqref{eq:lower} before the relative entropy is replaced by the $\chi^2$-divergence. The script also checks the inequality from \cite{Hoeffding1956} on $2{,}000$ random weight vectors with $n<30$. The quantity $n\|P^{\circ2}\delta-p^2\delta\|^2/p^2$ of Lemma~\ref{lem:had} has sample means between $2.4$ and $5.0$, computed for $V^\perp$ when $k>n/2$. These computations are not used in the proofs.

The sampler of \cite{GuetzZonotope2026} can also use the $\ell_1$ Lewis weights of $A$, the solution of $w_i^2=A_i^{\mathsf T}(A\,\mathrm{diag}(w)^{-1}A^{\mathsf T})^{-1}A_i$, where $A_i$ is the $i$-th column. A first-order calculation, which we have not made rigorous, suggests that for them
$\Phi$ exceeds its minimum by about $\frac12(\frac p{2-p})^2$, which is $0.056$ at $n=2k$ and $0.18$ at $n=\frac43k$. In the same simulations, after $300$ iterations of the fixed-point equation, the mean excess over the numerical minima is between $0.051$ and $0.057$ at $n=2k$ and between $0.176$ and $0.181$ at $n=\frac43k$.
So Lewis weights appear to be asymptotically optimal here only when $k/n\to0$.
\end{remark}

\section{Columns of unequal length}\label{sec:lengths}

Theorem~\ref{thm:weights} assumes that the row space is uniformly random, as it is for a matrix with independent standard Gaussian entries. When the lengths vary widely the weights
$e^{\xi_i}$ and uniform weights can both be far from optimal (Table~\ref{tab:lengths}). Weighting each column by its length takes the lengths out of the
bound. Let $U_k$ be a $k\times k$ matrix whose columns are independent uniformly distributed unit vectors, and put
\[
  \rho_k^2=\frac{(\E|\det U_k|)^2}{\E(\det U_k)^2} .
\]

\begin{proposition}\label{prop:lengths}
Let $a_i=l_i\theta_i$ for $i=1,\dots,n$, where $\theta_1,\dots,\theta_n$ are independent uniformly distributed unit vectors in $\R^k$ and the lengths
$l_i>0$ are fixed, or random and independent of the $\theta_i$. With the weights $w_i=|a_i|=l_i$ the acceptance rate $R=Z(A)/u_w(A)$ satisfies
\[
  \E R^2\ge\rho_k^2=\sqrt{\frac2\pi}\,\frac1{\psi(k+1)}\Big(\frac k{\psi(k)^2}\Big)^k .
\]
Moreover $\rho_k^2>\sqrt{2/\pi}\,(k+2/\pi)^{-1/2}$, and $\sqrt k\,\rho_k^2\to\sqrt{2e/\pi}$ as $k\to\infty$.
\end{proposition}

\begin{proof}
Condition on the lengths. By the Cauchy--Binet formula, $Z(A)=\sum_Bl_B|\det U_B|$ and
\[
  u_w(A)^2=e_k(l)\sum_B\frac{(\det A_B)^2}{l_B}=e_k(l)\sum_Bl_B(\det U_B)^2,
\]
where $l_B=\prod_{i\in B}l_i$ and $U_B$ is the matrix of the $\theta_i$, $i\in B$. Each $U_B$ has the law of $U_k$, so $\E Z=e_k(l)\,\E|\det U_k|$ and
$\E u_w^2=e_k(l)^2\,\E(\det U_k)^2$. By the Cauchy--Schwarz inequality, $(\E Z)^2=(\E[R\,u_w])^2\le\E R^2\,\E u_w^2$, which is the bound.

For the value, write the columns of a $k\times k$ Gaussian matrix $G$ as $|g_i|\theta_i$, with $|g_i|$ a $\chi_k$ variable independent of $\theta_i$. Then
$m_k=\psi(k)^k\,\E|\det U_k|$ and $k!=\E(\det G)^2=k^k\,\E(\det U_k)^2$, so $\rho_k^2=(m_k^2/k!)\,(k/\psi(k)^2)^k$, and Lemma~\ref{lem:gauss} gives the formula.
By Lemma~\ref{lem:chi}(b), $\psi(k)^2\le k-1+2/\pi<k$ and $\psi(k+1)^2\le k+2/\pi$, which gives the lower bound. By Stirling's formula
$\psi(k)^2=k-\frac12+O(k^{-1})$, so $(k/\psi(k)^2)^k\to e^{1/2}$, and $\psi(k+1)\sim\sqrt k$.
\end{proof}

So for columns in random directions, whatever their lengths, the root mean square of the acceptance rate with length weights is at least $\rho_k$, which is
asymptotic to $(2e/(\pi k))^{1/4}$; for example $\rho_{10}\approx0.637$, $\rho_{100}\approx0.362$ and $\rho_{400}\approx0.256$. Theorem~\ref{thm:weights} gives the same constant for Gaussian
matrices with the optimal weights, with $\kappa$ in place of $k$. The proposition bounds a mean square only. Since $R\le1$, it gives $\P(R^2\ge\rho_k^2/2)\ge\rho_k^2/2$, but
it says nothing about the rate for most matrices; Theorem~\ref{thm:fixedk} does, for fixed $k$ and lengths none of which carries a fixed fraction of the total. The ancillary script \texttt{annealed\_check.py} enumerates every minor of $3{,}000$ matrices in each of $16$ cases, with
$k$ from $2$ to $5$ and one fixed length vector per case: equal lengths, a uniform draw on $[0,1]^n$, a lognormal draw, or $k-1$ lengths a thousand times the others. The sample mean of $R^2$ exceeds $\rho_k^2$ by
at least $0.011$ in every case, and its estimated standard error is below $0.00311$.

\subsection*{Explicit weights for unequal lengths}
Two cheap corrections of the weights of Theorem~\ref{thm:weights} suggest themselves. The first, the corrected weights, multiplies by the lengths: $w_i=|a_i|\,e^{\bar\xi_i}$, where $\bar\xi$ is
$\xi$ computed for the matrix $\bar A$ with columns $a_i/|a_i|$. The second takes one Newton step on $F(x)=2\log u_{e^x}(A)$ with the Hessian replaced by its diagonal. Let $P_0$ and $P_2$ be the laws on $k$-sets with
$P_0(B)\propto w_B$ and $P_2(B)\propto(\det A_B)^2/w_B$. Then $\partial F/\partial x_i=P_0(i\in B)-P_2(i\in B)$ \cite{GuetzZonotope2026}, and the step is
\[
  x_i\leftarrow x_i+\max\Big(-\frac12,\min\Big(\frac12,\frac{P_2(i\in B)-P_0(i\in B)}{P_0(i\in B)P_0(i\notin B)+P_2(i\in B)P_2(i\notin B)}\Big)\Big).
\]
From uniform weights, where $P_0(i\in B)=p$ and $P_2(i\in B)=h_i$, the step agrees with $\xi_i$ to first order in $h_i-p$. The first correction uses one QR factorisation. Starting there, the step uses another QR factorisation and
prefix and suffix tables of elementary symmetric polynomials. Neither correction iterates.

\begin{table}[t]
\centering
\caption{Acceptance rate of the exact sampler for several weightings, divided by the best rate among the seven tested weightings, which the output of L-BFGS attained throughout:
smallest value over $20$ matrices per size (Gaussian, $Z_U$ and heavy columns: two to four sizes, as listed in the text). The ratios use $u_w$ directly, up to rounding, with no Monte Carlo error.
A column in every basis can prevent a finite minimiser. $Z_N$, $Z_{\mathrm{Exp}}$: lengths normal with mean $50$ and standard deviation $50/3$, or exponential with mean $30$, truncated to $[0,100]$;
heavy columns: Gaussian columns multiplied by $e^{2\eta_i}$, $\eta_i$ standard normal; graph: reduced incidence matrix of a random connected graph, ``reduced'' with the columns that lie in every basis
contracted, by projecting the remaining columns onto the orthogonal complement of their span.}\label{tab:lengths}
\begin{tabular}{lcccc}
\toprule
family & $e^{\xi_i}$ & $|a_i|e^{\bar\xi_i}$ & after one step & Lewis\\
\midrule
Gaussian & 0.993 & 0.996 & 1.000 & 0.887 \\
$Z_U$ & 0.0029 & 0.910 & 0.999 & 0.058 \\
$Z_N$ & 0.43 & 0.986 & 1.000 & 0.61 \\
$Z_{\mathrm{Exp}}$ & $6\cdot10^{-4}$ & 0.929 & 0.999 & 0.032 \\
heavy columns & $3\cdot10^{-8}$ & 0.876 & 0.998 & 0.0026 \\
graph & 0.86 & 0.85 & 0.975 & 0.95 \\
graph, reduced & 0.66 & 0.63 & 0.93 & 0.61 \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Observations]\label{rem:lengths}
Table~\ref{tab:lengths} compares these weights with the $\ell_1$ Lewis weights of \cite{GuetzZonotope2026} and with the output of quasi-Newton iteration (L-BFGS), on
Gaussian matrices of sizes $30\times120$, $100\times200$ and $75\times100$, $Z_U$ of sizes $30\times60$, $100\times200$, $100\times120$ and $30\times600$, $Z_N$ of size
$100\times170$, $Z_{\mathrm{Exp}}$ of size $100\times150$, heavy columns of sizes $30\times120$ and $100\times200$, and graphs with $31$ vertices and $120$ edges or $101$ vertices and $200$ edges. Starting from $|a_i|e^{\bar\xi_i}$, the step
comes within $0.2\%$ of the L-BFGS rate on every tested matrix in Table~\ref{tab:lengths} that is not a graph. The smallest ratio on the graphs is about $0.931$. On the instances of the benchmark of \cite{GuetzZonotope2026}, the
plug-in estimate of the expected number of walks per exact sample is $1.95$ against $61$ with Lewis weights for $Z_{\mathrm{Exp}}$, $1.71$ against $9.1$ for heavy columns
$30\times120$, and $2.23$ against $6.3$ for $Z_U$ $100\times200$. For importance sampling the differences are smaller. Over $2{,}000$ draws per weighting on each of $32$ matrices that are not graphs (ten from the benchmark, eighteen more Gaussian matrices and four
XY-interval matrices of \cite{GuetzZonotope2026}), the pooled
effective sample fractions range from about $0.795$ to $0.972$ for the corrected weights $|a_i|e^{\bar\xi_i}$, the step, the Lewis weights and L-BFGS, against about $0.78$ to $0.97$ for $e^{\xi_i}$ and $0.46$ to $0.97$
for uniform weights; on $Z_{\mathrm{Exp}}$ the Lewis weights reach $0.864$ and the others $0.956$ to $0.959$. Started from the Lewis weights, L-BFGS took about $0.006$ to $3.04$ seconds on these instances, with ten processes running, which is the time of at most sixteen draws, so the explicit weights save little time. Their interest is that they are explicit. These observations are not proved here; the step was
added after a first look at one matrix per family, and the sweep uses seeds $1$ to $20$ for each size, including that first matrix, so it is not a disjoint test set.
\end{remark}

\section{The average cost, and fixed rank}\label{sec:cost}

Corollary~\ref{cor:sampler} bounds the number of proposals for most Gaussian matrices. Its average over matrices needs more,
because on a rare event $1/X$ can be as large as $\sqrt N$. For a fixed matrix and weights $w$ the number of proposals per exact sample is
geometric with mean $1/R_w$. Write $\mu=\E X$ and $D=X/\mu-1$.

\begin{theorem}\label{thm:cost}
There is an absolute constant $C$ such that for all $1\le k<n$
\[
  \Big|\,\mu\,\E\frac1X-1-\frac{\Var X}{\mu^2}\Big|\le\frac C{n^{5/4}} .
\]
Let $A$ be a $k\times n$ matrix with independent standard Gaussian entries. With uniform weights the expected number of
proposals per exact sample, averaged over $A$, is $\E(1/X)\le C\kappa^{1/4}$ for all $1\le k<n$. As $k$ and $n-k$ tend
to infinity, $\mu\,\E(1/X)=1+(1+o(1))/(8n)$, and
\[
  \E\frac1X\sim\Big(\frac{\pi\kappa}2\Big)^{1/4},\qquad \E\frac1{\max_wR_w}\sim\Big(\frac{\pi\kappa}{2e}\Big)^{1/4}.
\]
\end{theorem}

The proof combines high moments of $D$, from the Poincar\'e inequality of Section~\ref{sec:clt}, with a negative moment of $X$.

\begin{lemma}\label{lem:highmom}
For $\varepsilon>0$ let $X_\varepsilon=N^{-1/2}\sum_B((\det Q_B)^2+\varepsilon^2)^{1/2}$. Then $|\nabla X_\varepsilon|\le1$ in the notation of
Section~\ref{sec:clt}, and for every integer $r\ge1$, $\E D^{2r}\le C_r\,n^{-(r+1)/2}$, where $C_r$ depends only on $r$.
\end{lemma}

\begin{proof}
Since $(\det Q_B)^2=\det P_{BB}$, $X_\varepsilon$ is a smooth function of $P$. Let $q_1,\dots,q_k$ be an orthonormal basis of
$V$, the rows of $Q$, and $r_1,\dots,r_m$ one of $V^\perp$, and let $v=q_1\wedge\dots\wedge q_k$, whose coordinates are the
$\det Q_B$. For an antisymmetric matrix $H$ the derivative at $t=0$ of $(e^{tH}q_1)\wedge\dots\wedge(e^{tH}q_k)$ is
$\sum_iq_1\wedge\dots\wedge Hq_i\wedge\dots\wedge q_k$. The component of $Hq_i$ along $q_j$ contributes nothing for $j\ne i$, and
$\langle q_i,Hq_i\rangle=0$, so the derivative is $\sum_{i,l}\langle r_l,Hq_i\rangle\,v_{il}$, where $v_{il}$ is $v$ with $q_i$
replaced by $r_l$. The $v_{il}$ are orthonormal, so the squared norm of the derivative is $\sum_{i,l}\langle r_l,Hq_i\rangle^2$.
The numbers $\langle r_l,Hq_i\rangle$ are entries of the matrix of $H$ in the orthonormal basis $(q,r)$, at most one from each
pair of entries placed symmetrically about the diagonal, so this is at most $\sum_{a<b}H_{ab}^2$, half the squared Frobenius
norm of $H$. The function $g(v)=N^{-1/2}\sum_B(v_B^2+\varepsilon^2)^{1/2}$ is even in each coordinate, and its gradient has
Euclidean norm at most $N^{-1/2}(\sum_B1)^{1/2}=1$. For $c$ with $\sum_{a<b}c_{ab}^2=1$ and $H=\sum_{a<b}c_{ab}\Omega_{ab}$ the
chain rule therefore gives $|\sum_{a<b}c_{ab}(X_\varepsilon)_{ab}|\le1$, and the supremum of the left side over such $c$ is
$|\nabla X_\varepsilon|$.

Let $D_\varepsilon=X_\varepsilon/\mu-1$. Fact~(ii) of Section~\ref{sec:clt}, applied to $D_\varepsilon^r$, gives
$\Var(D_\varepsilon^r)\le r^2\,\E D_\varepsilon^{2r-2}/((n-1)\mu^2)$. As $0\le X_\varepsilon-X\le\varepsilon\sqrt N$, letting
$\varepsilon\to0$ gives the same inequality for $D$. With $(\E D^r)^2\le\E D^2\,\E D^{2r-2}$,
\[
  \E D^{2r}\le\Big(\E D^2+\frac{r^2}{(n-1)\mu^2}\Big)\,\E D^{2r-2} .
\]
By Theorem~\ref{thm:main}(c) and (d), $\E D^2<1/(8n)$ and $\mu^{-2}<2.06\,\kappa^{1/2}\le1.03\,n^{1/2}$, as $\kappa\le n/4$. So the
bracket is at most $3r^2n^{-1/2}$, and induction on $r$ gives the bound.
\end{proof}

\begin{lemma}\label{lem:negmom}
Let $k\le n/2$, and for $j\ge1$ let
\[
  e_j=\E\Big(\frac{\chi_j}{\sqrt j}\Big)^{-3/4}=\frac{\Gamma(\frac j2-\frac38)}{(\frac j2)^{-3/8}\,\Gamma(\frac j2)} .
\]
Then $\E X^{-3/2}\le(e_1e_2\cdots e_k)^2\le C\,k^{33/32}$.
\end{lemma}

\begin{proof}
Let $G=LQ$ be as in Lemma~\ref{lem:gauss}, and put $Y_B=|\det G_B|/\sqrt{k!}$ for $k$-subsets $B$ and $H=|\det L|/\sqrt{N\,k!}$.
Then $N^{-1}\sum_BY_B=HX$, the variables $H$ and $X$ are independent, and $\E H^2=1$ by the formula for $\E(\det L)^2$ in
Section~\ref{sec:moments}. By Jensen's inequality $\E H^{-3/2}\ge(\E H^2)^{-3/4}=1$, so $\E X^{-3/2}\le\E(HX)^{-3/2}$. As
$2k\le n$, we may choose an ordered pair $(B,C)$ of disjoint $k$-subsets uniformly at random, independently of $G$. Each of
$B$ and $C$ is then uniform, so $HX$ is the conditional mean of $(Y_B+Y_C)/2$ given $G$. Jensen's inequality for
$y\mapsto y^{-3/2}$, followed by the inequality between the arithmetic and geometric means, gives
\[
  \E(HX)^{-3/2}\le\E\Big(\frac{Y_B+Y_C}2\Big)^{-3/2}\le\E(Y_BY_C)^{-3/4}=\big(\E Y_B^{-3/4}\big)^2,
\]
because $G_B$ and $G_C$ are independent Gaussian matrices. By Bartlett's decomposition (the proof of
Lemma~\ref{lem:gauss} with $n=k$), $|\det G_B|$ is a product of independent $\chi_j$ variables, $j=1,\dots,k$, so
$\E Y_B^{-3/4}=e_1\cdots e_k$, each factor being finite since $j-\frac34>0$. By Stirling's formula,
$\log(\Gamma(x+b)/\Gamma(x))=b\log x+b(b-1)/(2x)+O(x^{-2})$ for fixed $b$; with $x=\frac j2$ and $b=-\frac38$ this gives
$\log e_j=\frac{33}{64j}+O(j^{-2})$, and summing over $j\le k$ gives the last bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cost}]
$X_{k,n}$ and $X_{n-k,n}$ have the same law, so let $k\le n/2$. Since $(1+D)^{-1}=1-D+D^2-D^3/(1+D)$ and $\E D=0$,
\[
  \mu\,\E\frac1X=1+\frac{\Var X}{\mu^2}-\E\frac{D^3}{1+D} .
\]
Where $D\ge-\frac12$, $|D^3/(1+D)|\le2|D|^3$, and $\E|D|^3\le(\E D^2\,\E D^4)^{1/2}\le Cn^{-5/4}$ by
Lemma~\ref{lem:highmom}. Where $D<-\frac12$, $|D|\le1$ because $X>0$, so by H\"older's inequality the contribution is at most
$(\E(1+D)^{-3/2})^{2/3}\,\P(D<-\frac12)^{1/3}$. By Lemma~\ref{lem:negmom} and Theorem~\ref{thm:main}(d),
$\E(1+D)^{-3/2}=\mu^{3/2}\,\E X^{-3/2}\le C\kappa^{-3/8}k^{33/32}\le Ck^{21/32}$, as $\kappa\ge k/2$; and
$\P(D<-\frac12)\le2^{20}\E D^{20}\le Cn^{-11/2}$ by Lemma~\ref{lem:highmom} with $r=10$. The product is at most
$Ck^{7/16}n^{-11/6}\le Cn^{-67/48}$, which is smaller than $n^{-5/4}$. This proves the expansion.

For a Gaussian matrix the row space is uniform (Lemma~\ref{lem:gauss}), and with uniform weights the acceptance rate is $X$, so the
average number of proposals is $\E(1/X)=\mu^{-1}(1+O(1/n))$, by the expansion and Theorem~\ref{thm:main}(c); and
$\mu^{-1}\le C\kappa^{1/4}$ by Theorem~\ref{thm:main}(d). When $k$ and $n-k$ tend to infinity, $n\Var X/\mu^2\to\frac18$ and
$\mu\,\kappa^{1/4}\to(2/\pi)^{1/4}$, by Theorem~\ref{thm:main}(c) and (d), which gives the first two asymptotic statements.
For the best weights let $R=\max_wR_w$, so that $X/R\in(0,1]$ tends to $e^{-1/4}$ in probability by Theorem~\ref{thm:weights}. The variable
$\mu/X$ is nonnegative, tends to $1$ in probability by Corollary~\ref{cor:conc}, and has mean tending to $1$; as
$\E|\mu/X-1|=2\,\E(1-\mu/X)^++\E(\mu/X)-1$ and the first term tends to $0$ by bounded convergence, $\E|\mu/X-1|\to0$. Hence
\[
  \big|\mu\,\E(1/R)-e^{-1/4}\big|\le\E\big[(X/R)\,|\mu/X-1|\big]+\E\big|X/R-e^{-1/4}\big|\to0,
\]
and $\mu^{-1}\sim(\pi\kappa/2)^{1/4}$ gives the last statement.
\end{proof}

When $k$ and $n-k$ both grow, the average cost thus exceeds the reciprocal of the mean rate only by a relative $1/(8n)$, which is
of smaller order than the fluctuations of $X$ themselves.

\begin{corollary}\label{cor:explicitcost}
Let $A$ be a $k\times n$ matrix with independent standard Gaussian entries, and let $R_\xi$ be the acceptance rate with the
explicit weights $e^{\xi_i}$ of Theorem~\ref{thm:weights}. Then $\E(1/R_\xi)\le\E(1/X)\le C\kappa^{1/4}$ for all $1\le k<n$,
and as $k$ and $n-k$ tend to infinity,
\[
  \E\frac1{R_\xi}\sim\Big(\frac{\pi\kappa}{2e}\Big)^{1/4},
\]
the same asymptotic mean cost as with the best weights.
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:explicit}, $X/R_\xi\in(0,1]$, which gives the first inequality; the second is
Theorem~\ref{thm:cost}. By Theorem~\ref{thm:weights}, $X/R_\xi\to e^{-1/4}$ in probability. The last part of the proof
of Theorem~\ref{thm:cost} used only these two properties of $\max_wR_w$, so it applies with $R=R_\xi$.
\end{proof}

We turn to fixed $k$. Let $a_i=l_i\theta_i$ be as in Proposition~\ref{prop:lengths}, put
\[
  s=\frac{\sum_il_i^2}{(\sum_il_i)^2},
\]
and let $R_l$ be the acceptance rate with the weights $w_i=l_i$. Then $s\ge1/n$, and $s\le\max_il_i/\sum_il_i\le s^{1/2}$, so $s$ is
small exactly when no column carries a fixed fraction of the total length.

\begin{theorem}\label{thm:fixedk}
Fix $k\ge1$ and let the lengths be fixed. For every $\varepsilon>0$ there are $M$ and $s_0>0$, depending only on $k$ and
$\varepsilon$, such that whenever $s\le s_0$,
\[
  \P\big(|R_l-\rho_k|>Ms\big)<\varepsilon\qquad\text{and}\qquad\P\big(\textstyle\max_wR_w>e^{Ms}R_l\big)<\varepsilon .
\]
In particular, for random lengths independent of the directions with $s\to0$ in probability, $R_l=\rho_k+O_{\mathrm p}(s)$ and
$\max_wR_w=R_l\,(1+O_{\mathrm p}(s))$.
\end{theorem}

\begin{proof}
Both rates are unchanged when all $l_i$ are multiplied by one constant, so let $\sum_il_i=1$. Then $s=\sum_il_i^2$ and
$\max_il_i\le s^{1/2}$. Below $C$ depends only on $k$, and we assume $k^2s\le\frac14$; then $n\ge1/s\ge4k^2$.

\emph{Length weights.} By the proof of Proposition~\ref{prop:lengths}, $R_l=T_1/T_2^{1/2}$ with
$T_r=e_k(l)^{-1}\sum_Bl_B|\det U_B|^r$, and $\E T_r=\tau_r=\E|\det U_k|^r$, so that $\rho_k=\tau_1/\tau_2^{1/2}$. Two
summands whose index sets $B$ and $B'$ share at most one index are uncorrelated: if they are disjoint the summands are
independent, and if $B\cap B'=\{i\}$ then, given $\theta_i$, the two are conditionally independent and, by rotational
invariance, each has its unconditional law. Since $|\det U_B|\le1$ by Hadamard's inequality, $\Var T_r$ is at most the
probability that two independent random $k$-subsets, each with law $l_B/e_k(l)$, share at least two indices. A $k$-subset
with this law is the set of values of $k$ independent draws from the law $(l_i)$ conditioned to be distinct, an event of
probability $k!\,e_k(l)\ge1-\binom k2s\ge\frac12$. Without the conditioning, the event that two given draws of one such
$k$-tuple equal two given draws of an independent one has probability $s^2$. So $\Var T_r\le4k^4s^2$, and since
$\tau_2=k!/k^k>0$ the first claim follows from Chebyshev's inequality.

\emph{Best weights.} We use the notation of Section~\ref{sec:weights} for a matrix $Q$ with orthonormal rows spanning the row
space of $A$, with $p=k/n$; the reduction there to $k\le n-k$ is not needed here. Let $x\in\R^n$ satisfy $\sum_i\nu(x_i)=k$,
and put $\nu_i=\nu(x_i)$ and $\pi_i=e^{-x_i}\,Q_i^{\mathsf T}(Q\,\mathrm{diag}(e^{-x})\,Q^{\mathsf T})^{-1}Q_i$. The derivation of
\eqref{eq:lower}, before the last bound on $\nu_i(1-\nu_i)$, used nothing about the point $\xi$, and \eqref{eq:bern} gives
$\Phi(x)-F(x)$. So
\begin{equation}\label{eq:anyx}
  \Phi(x)-\min\Phi\le\log\frac{\P(Y=k)}{\P(\mathrm{Bin}(n,p)=k)}+\sum_i\frac{(\pi_i-\nu_i)^2}{\nu_i(1-\nu_i)} .
\end{equation}
Let $c>0$ solve $\sum_icl_i/(1+cl_i)=k$, and take $e^{x_i}=qcl_i/p$, so that the weights $e^{x_i}$ are proportional to
$l_i$ and $\nu_i=cl_i/(1+cl_i)$. As $k\ge\sum_icl_i/(1+c\max_jl_j)$, we have $k\le c\le k/(1-ks^{1/2})\le2k$, hence
$cl_i\le1$, and $c-k=\sum_ic^2l_i^2/(1+cl_i)\le4k^2s$. So $|\nu_i-kl_i|\le c^2l_i^2+(c-k)l_i\le8k^2s^{1/2}l_i$ and
$\nu_i(1-\nu_i)\ge kl_i/4$. Since $\max_wR_w/R_l=\exp((\Phi(x)-\min\Phi)/2)$, it remains to bound the two terms
of \eqref{eq:anyx}.

The numbers $\pi_i$ do not change when $Q$ is replaced by $A$ and $e^{x}$ by $l$, so $\pi_i=l_i\,\theta_i^{\mathsf T}M^{-1}\theta_i$ with
$M=\sum_jl_j\theta_j\theta_j^{\mathsf T}$. Here $\E M=I/k$ and $\E\|M-I/k\|^2=(1-\frac1k)s$ in the Frobenius norm. When
$\|M-I/k\|\le\frac1{2k}$, $\|M^{-1}-kI\|_{\mathrm{op}}\le2k^2\|M-I/k\|$, so $|\pi_i-kl_i|\le2k^2l_i\|M-I/k\|$ and the sum
in \eqref{eq:anyx} is at most $\frac4k\sum_il_i(2k^2\|M-I/k\|+8k^2s^{1/2})^2\le C(\|M-I/k\|^2+s)$. With probability at
least $1-\varepsilon$, $\|M-I/k\|^2\le s/\varepsilon$, which is at most $1/(4k^2)$ when $s\le\varepsilon/(4k^2)$.

For the first term, $Y$ is a sum of independent Bernoulli variables with parameters $\nu_i$, so
\[
  \P(Y=k)=\prod_i(1-\nu_i)\;e_k\Big(\frac{\nu}{1-\nu}\Big)=\frac{c^k\,e_k(l)}{\prod_i(1+cl_i)} .
\]
Here $1-\binom k2s\le k!\,e_k(l)\le1$, $1\le(c/k)^k\le e^{4k^2s}$, and $c-c^2s/2\le\sum_i\log(1+cl_i)\le c$, so
$\P(Y=k)=e^{O(s)}k^ke^{-k}/k!$. Also $\P(\mathrm{Bin}(n,k/n)=k)=e^{O(1/n)}k^ke^{-k}/k!$, and $1/n\le s$. So the first term is $O(s)$,
deterministically, and with probability at least $1-\varepsilon$, $\Phi(x)-\min\Phi\le Cs(1+1/\varepsilon)$. For random
lengths apply this conditionally on the lengths, on the event $s\le s_0$.
\end{proof}

\begin{corollary}\label{cor:fixedk}
Let $A$ be a $k\times n$ matrix with independent standard Gaussian entries, with $k$ fixed and $n\to\infty$, and let $l_i$ be the
lengths of its columns. Put $x_k=(\sqrt{2/\pi}/\psi(k+1))^{1/2}$ and
\[
  g_k=\frac{\rho_k}{x_k}=\Big(\frac k{\psi(k)^2}\Big)^{k/2}.
\]
Then $R_l=\rho_k+O_{\mathrm p}(1/n)$, $\max_wR_w=\rho_k+O_{\mathrm p}(1/n)$ and $X=x_k+O_{\mathrm p}(n^{-1/2})$, so $\max_wR_w/X\to g_k$ in
probability; and for $R=R_l$ and for $R=\max_wR_w$,
\[
  \sqrt n\,\Big(\frac R{g_kX}-1\Big)\longrightarrow N\big(0,\;k\,\psi(k+1)^2-k^2-\tfrac k2\big)\quad\text{in law.}
\]
\end{corollary}

\begin{proof}
The columns are $|a_i|\theta_i$ with $|a_i|$ a $\chi_k$ variable independent of the uniform unit vector $\theta_i$, and
$s=\sum_i|a_i|^2/(\sum_i|a_i|)^2=O_{\mathrm p}(1/n)$ by the law of large numbers. Theorem~\ref{thm:fixedk} gives the first two
statements. By Theorem~\ref{thm:main}(a) and Stirling's formula $\E X=x_k+O(1/n)$, and $\Var X=O(1/n)$ by
Theorem~\ref{thm:main}(c); this gives the third. The formula for $g_k$ follows from those for $\rho_k$ in
Proposition~\ref{prop:lengths} and for $x_k$. Finally $R/(g_kX)-1=x_k/X-1+O_{\mathrm p}(1/n)$, and $x_k/X-1=\E X/X-1+O_{\mathrm p}(1/n)$.
By Theorem~\ref{thm:clt}(c) and Remark~\ref{rem:numerics}, $\sqrt n\,(X/\E X-1)$ converges in law to a centred normal variable with
the stated variance, and so does $\sqrt n\,(\E X/X-1)$, the limit law being symmetric.
\end{proof}

So for Gaussian matrices of fixed rank the best weights gain the factor $g_k$, and the length weights already achieve it.
Numerically $g_1=\sqrt{\pi/2}\approx1.2533$, $g_2=4/\pi\approx1.2732$, $g_3=(3\pi/8)^{3/2}\approx1.2787$ and $g_{10}\approx1.2835$, and
$g_k\to e^{1/4}\approx1.2840$ by the proof of Proposition~\ref{prop:lengths}, the limit of Theorem~\ref{thm:weights}. As
$\max_wR_w/X$ depends only on the row space, the limit $g_k$ holds whenever the row space is uniform, and, by the duality of
Section~\ref{sec:weights}, $\max_wR_w/X\to g_{n-k}$ when instead $n-k$ is fixed.

\section{Open questions}

The order of the distance in Theorem~\ref{thm:clt}(b), and bounds in total variation or for the distribution function of the
same quality, are open. So are the rate of convergence in Theorem~\ref{thm:weights}, a bound for most matrices in place of the mean square of Proposition~\ref{prop:lengths} when $k$ grows or a few columns carry a fixed fraction of the total length, and a proof that the corrected weights of Section~\ref{sec:lengths} are close to optimal for columns in random directions when $k$ grows.

\subsection*{Code}
The ancillary files are \texttt{moments.py}, which evaluates the formulas and runs the checks of
Remark~\ref{rem:numerics} that concern it in about half a minute, \texttt{variance.py}, which runs the others, \texttt{clt.py}, which runs the checks of Section~\ref{sec:clt}, \texttt{optimal.py}, which runs those of Section~\ref{sec:weights} in about a minute, \texttt{annealed\_check.py} and \texttt{explicit\_weights.py}, which run those of Section~\ref{sec:lengths}, the second with the sampler code of \cite{GuetzZonotope2026}, and \texttt{scaling.py} with \texttt{scaling\_table.py}, which made
and summarise the runs of Table~\ref{tab:sampler} using the sampler code of \cite{GuetzZonotope2026}, with every run's
output (Apache-2.0). They are archived as \href{https://doi.org/10.5281/zenodo.25217609}{doi:10.5281/zenodo.25217609}.

\section*{A note on process}\label{process}
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text,
software and other artifacts of this program were primarily generated by AI coding harnesses (OpenAI
Codex and Anthropic Claude Code) operating adversarially: results were reviewed in multi-model audits,
each system checking work produced by the other. The author designed and directed the research program.
The numerical observations cover only the instances computed.

The decision to circulate this document is the author's; the mathematics itself awaits external
verification. Accordingly, the results are offered as \emph{proof candidates pending external review},
and no claim in this document should be treated as established until that review has occurred.

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}